\documentclass[reqno]{amsart}
\usepackage{amsmath,amssymb,graphicx,booktabs,tikz}
\usepackage[expansion=false]{microtype}
\usepackage{hyperref}
\hypersetup{colorlinks=true,allcolors=blue!50!black,
  pdfauthor={Ilyas Bayramov and Nikolay Bogachev},
  pdftitle={Affine periods, Morita covers and first cohomology of mapping class groups}}
\definecolor{ink}{HTML}{114D59}
\definecolor{pine}{RGB}{9,95,93}
\definecolor{copper}{HTML}{AD4127}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\Mod}{\operatorname{Mod}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\I}{\mathcal I}
\newcommand{\K}{\mathcal K}
\newcommand{\D}{\mathcal D}
\newcommand{\OO}{\mathcal O}
\newcommand{\Vbar}{\overline V}
\newcommand{\Span}{\operatorname{span}}
\numberwithin{equation}{section}
\newcommand{\M}{\mathcal M}
\newcommand{\Mb}{\overline{\mathcal M}}
\newcommand{\PP}{\mathbb P}
\newcommand{\V}{\mathcal V}
\newcommand{\rH}{\overline{H}{}^{1}}
\newcommand{\Alb}{\operatorname{Alb}}
\newcommand{\End}{\operatorname{End}}

\title[Affine periods and Morita covers]{Affine periods, Morita covers and first cohomology of mapping class groups}
\author{Ilyas Bayramov}
\address[Ilyas Bayramov]{Higher School of Economics, Moscow, Russia}

\author{Nikolay Bogachev}
\address[Nikolay Bogachev]{University of Toronto Scarborough, Toronto, ON, Canada}

\date{December 17, 2026}
\begin{document}
\begin{abstract}
We compute the rational first homology of the kernel of Yang's linear representation of the closed genus-four mapping class group. The affine periods give the entire homology, of dimension $162$, and remain exhaustive under finite refinements from the quotient by the Johnson kernel. The same module accounts for a jump of $162$ in the cyclic covers defined by Morita's homomorphism, exactly at degrees divisible by three in genus four. We describe the periods of reducible mapping classes and the Albanese map of the cover. We prove descent under point forgetting for finite-dimensional unitary coefficients and deduce the unpointed Putman--Wieland assertion for unramified covers in genus four. A single lantern detects reduced unitary cohomology in the genus-four quotient by cubes of twists.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

Let $G_g=\Mod(\Sigma_g)$ be the orientation-preserving mapping class group of a closed oriented surface of genus $g$. Write $\I_g$ for its Torelli group and $\K_g$ for the Johnson kernel, generated by Dehn twists about separating curves \cite{PutmanJohnson}. We use $b_i(B)=\dim_{\Q}H_i(B;\Q)$ for a group $B$. For an affine action $(R,b)$, the restriction of $b$ to $\ker R$ is a homomorphism. We ask when its periods determine the rational first homology of $\ker R$.

Set $G=G_4$. Fix a primitive cube root of unity $\zeta=e^{2\pi i/3}$ and put $K=\Q(\zeta)$. Yang \cite{YangFour} constructs an affine action $(R,b_Y)$ of $G$ on $V_K=K^{81}$ from the genus-three construction of Fu \cite{FuSurface}. The linear part $R$ has finite image $Q$, and $N=\ker R$ has $b_1(N)\ge 162$. Put $V=V_K\otimes_K\C$. Our first result identifies the whole module.

\begin{theorem}\label{intro:exact}
The period map $b_Y|_N$ induces a $Q$-equivariant isomorphism
$$
 H_1(N;\Q)\longrightarrow V_K.
$$
Consequently $H_1(N;\C)\cong V\oplus\Vbar$. Among the intermediate subgroups $N\le P\le G$ with $b_1(P)>0$, the least index $[G:P]$ is $44\,634\,240$. The subgroups attaining this index are conjugate and have $b_1=2$.
\end{theorem}

The proof of the module statement is given in Sections~\ref{input}--\ref{intermediate}, and the index computation in Section~\ref{least}. Andersen \cite[Proposition~2.7, pp.~19--20]{Andersen} computes the contribution of the two indicated constituents and the size of the vector orbit used here. To obtain an equality one must exclude the other constituents. The minimality assertion concerns the intermediate subgroups only.

The computation uses a twist $J$ separating two handles from two. This twist acts by a nontrivial scalar on $V$. Putting its affine fixed point at the origin makes the cocycle vanish on the centralizer of $J$. In a Humphries system only one twist crosses the cut. Two elements of the Torelli group constrain the value on that twist, and two braid relations determine the remaining coefficients. This argument allows an arbitrary finite-dimensional symplectic multiplicity space. In particular, for a finite-index subgroup $\Gamma\le G$ containing $\I_4$, the equality $b_1(N\cap\Gamma)=162$ already follows at this stage (Corollary~\ref{symplecticrefinements}). In \cite[Theorem~1.1]{PaperIII} we use this refinement to identify a $162$-dimensional component of the character variety of the genus-four mapping class group with one marked point.

\subsection*{The Johnson lattice}
If one assumes only $\K_4\le\Gamma$, the multiplicity spaces may carry a nontrivial action of the Johnson lattice $L_4=\I_4/\K_4$. In Section~\ref{rigidity} we track the weights of this lattice through the two braid relations. The resulting constraint recovers the contraction modulo three and also removes the nontrivial Jordan blocks on the coefficients of the cocycle. This yields the following stronger statement.
\begin{theorem}\label{centralcovers}
If $P$ is any finite-index subgroup of $G$ containing $[G,\K_4]$, then
$$
                         b_1(P)=2\dim_{\C} V^P .
$$
In particular $b_1(N\cap\Gamma)=162$ for every finite-index
$\Gamma\le G$ containing $\K_4$. All complex additive characters of this intersection
come by restriction from $N$.
\end{theorem}
This includes arbitrary finite refinements coming from the quotient
$G/\K_4$. The theorem imposes a condition on the finite quotient given
by the coset action. It does not bound the first Betti numbers of
unrestricted covers of $G$.

\subsection*{Cyclic covers of the Johnson kernel}
We use Morita's invariant homomorphism on the closed Johnson kernel
\cite[just before Theorem~3.1]{FaesMassuyeau}, divided by the positive generator
of its image. Explicitly,
$$
 \mathfrak d_g:\K_g\longrightarrow\Z,\qquad
 \mathfrak d_g(T_h)=h(g-h)/e_g,\qquad
 e_g=\gcd(g-1,2(g-2)),
$$
where $T_h$ cuts off genus $h$. The gcd formula follows from $h=1,2$
and the parity of $h(g-h)$ for odd $g$. Define
$\K_g(n)=\mathfrak d_g^{-1}(n\Z)$ and $\D_g=\ker \mathfrak d_g$.

Finite generation of $\K_g$ for $g\ge4$ follows from \cite[Theorem~A]{CEP}. In genus three we use finite generation of $H_1(\K_3;\Z)$ \cite{Gaifullin}.
\begin{theorem}\label{tower}
For $g\ge3$ and $n\ge1$,
$$
 b_1(\K_g(n))-b_1(\K_g)=
 \begin{cases}
  162&g=4\ \text{and }3\mid n,\\
  0&\text{otherwise}.
 \end{cases}
$$
For the infinite cyclic cover the corresponding difference is $161$
if $g=4$ and $-1$ otherwise.
\end{theorem}
This computes the change without requiring the value of $b_1(\K_4)$. In genus four, $\mathfrak d_4(T_1)=3$ and
$\mathfrak d_4(T_2)=4$. The former integer will control the deck action on homology.

In fact all terms from the second onward in the lower central series of $\K_g(n)$ depend only on $\gcd(n,3)$ for $g=4$ and are independent of $n$ for $g\ne4$. This integral result includes $n=0$ and follows directly from commuting lifts (Corollary~\ref{cor:morita}). For the numerical jump in genus four one still has to compute the two cubic eigenspaces. We do this in Section~\ref{covers}.

\subsection*{Geometry and dynamics}
The Albanese map of a smooth projective compactification of the cover, restricted to the open part, is quasi-finite. We also obtain an injective cup product in degree one (Section~\ref{geometry}). Section~\ref{jcomm} discusses abelian images of the Johnson kernel, using the finite generation and orbit results of \cite{PaperI}. These inputs are separate from the proofs of Theorems~\ref{intro:exact}, \ref{centralcovers} and \ref{tower}.
In Section~\ref{dynamics} we prove that, for $g\ge3$ and a normal
finite-index subgroup $\Gamma$ of $G_g$, the images of reducible
elements in any nonzero equivariant rational quotient of
$H_1(\Gamma;\Q)$ lie in a finite union of proper subspaces.
In genus four, for $N$, we obtain exactly $9\,840$ maximal subspaces
in the Zariski closure, of rational dimension $108$ in dimension $162$.
Reduction modulo two gives a test which applies arbitrarily deep in the
lower central series of the Johnson kernel.

\subsection*{The universal curve and finite covers}
Section~\ref{marked} studies descent under point forgetting for $g\ge4$ and virtual vanishing for $g\ge5$, in relation to the work of Yang \cite{Yang}, Fu \cite{Fu} and Andersen \cite{Andersen}. In genus four the statement about finite-dimensional unitary coefficients has the following geometric consequence. Let $f\colon Y\to B$ be the universal curve over a connected finite \'etale level of the moduli space of smooth curves of genus four. For every finite-rank unitary local system $\mathcal U$ on $Y$ we have
$$
                         H^0(B,R^1 f_*\mathcal U)=0
$$
by Corollary~\ref{verticalunitary}. In \cite[Theorem~1.5]{PaperIII} we apply this vanishing to the trace-free endomorphisms of a surface representation. Here we apply it to finite direct images to obtain the unpointed, unramified case of the Putman--Wieland conjecture \cite{PW} in genus four.

\begin{theorem}\label{intro:pw}
Let $q\colon\widetilde\Sigma\to\Sigma_4$ be a connected finite unramified cover of a closed surface of genus four. Let $\mathcal L(q)$ be the group of mapping classes of $\widetilde\Sigma$ represented by lifts of orientation-preserving homeomorphisms of $\Sigma_4$. Every nonzero vector in $H_1(\widetilde\Sigma;\C)$ has infinite orbit under every finite-index subgroup of $\mathcal L(q)$.
\end{theorem}

The cover need not be regular or characteristic. In the proof in Section~\ref{marked} we pass to a characteristic refinement to realize the relevant class in a family over a finite level. Only the finite-monodromy case of the vanishing is needed for this application.

\subsection*{The cubic quotient}
Cohomology is ordinary unless explicitly reduced.
We return to affine actions. In the genus-four
quotient $\Pi$ by all twist cubes, let $J_{12},J_{23}$ be two interior
twists of a lantern with one torus on each boundary. Put
$n=J_{23}J_{12}^{-1}$. In Yang's action this is a nonzero translation.
For an affine isometric action $A$ of $\Pi$ on a Hilbert space, $n$ has stable
displacement $\tau_A(n)=\lim_k\|A(n)^kx-x\|/k$. We prove that
for every fixed finite generating set $S$,
$$
      \inf_x\max_{s\in S}\|A(s)x-x\|\ \le\ C_S\,\tau_A(n).
$$
The constant is independent of the action. In particular
$\Pi/\langle\!\langle n^m\rangle\!\rangle$ has property \textup{(T)}
for every $m\ge1$, although $\Pi$ itself does not.
The proof in Sections~\ref{cub:periods} and \ref{cub:quotient} uses two boundary families on the compact moduli orbifold and is independent of the calculation of Johnson weights.

\subsection*{Acknowledgements}
We developed many of the main ideas of this paper during the first author's visits to the second author at the University of Toronto in July~2025 and December~2026. We thank the University of Toronto and the Fields Institute for their hospitality and the stimulating atmosphere they provided.

\begingroup\small\tableofcontents\endgroup

\section{Affine origins and periods}
\subsection*{Cocycles and changes of origin}
Fix a linear representation $R:G\to\mathrm{GL}(V)$. To compute
$H^1(G;V)$ we look for maps $b:G\to V$ satisfying the cocycle identity
\begin{equation}\label{cocycle}
                    b(fh)=b(f)+R(f)b(h).
\end{equation}
Why does an affine space enter this problem? Regard $b(f)$ as a
translation to be performed after applying $R(f)$, and set
$$
 \widehat R_b(f)(x)=R(f)x+b(f).
$$
Composing two such maps gives
$$
 \widehat R_b(f)\bigl(\widehat R_b(h)(x)\bigr)
      =R(fh)x+R(f)b(h)+b(f).
$$
Thus \eqref{cocycle} is exactly the condition that these affine maps
form an action of $G$. In homogeneous coordinates this is the matrix
action on $V\oplus\C$ given by
$$
 \begin{pmatrix}R(f)&b(f)\\0&1\end{pmatrix}
 \begin{pmatrix}x\\1\end{pmatrix}=\begin{pmatrix}R(f)x+b(f)\\1\end{pmatrix}.
$$
The affine space is the slice $V\times\{1\}$. In particular, when $G$
is a mapping class group, the fixed points we seek lie in the coefficient
space $V$. The surface will tell us which group elements commute.

Changing the origin to $v\in V$ amounts to writing $y=x-v$. In the new
coordinates the translation part becomes
$$
 b^v(f)=b(f)+(R(f)-I)v .
$$
The term added is a coboundary. Consequently $H^1(G;V)$ parametrizes
affine actions with prescribed linear part $R$ up to change of origin,
and for each such action
\begin{equation}\label{commonorigin}
\begin{aligned}
 {[b]}=0
 &\quad\Longleftrightarrow\quad
   b(f)=(I-R(f))v \text{ for some }v\in V\text{ and all }f\in G\\
 &\quad\Longleftrightarrow\quad
   \widehat R_b(G)\text{ has a common fixed point in }V .
\end{aligned}
\end{equation}
For a subgroup $A\le G$ the same statement applies to $[b]|_A$.
It is possible to choose an origin on each of several subgroups and
still have no single origin that works for all of them.

For a countable discrete group, requiring a common fixed point for every
affine isometric action on a Hilbert space is property \textup{(FH)}.
By the Delorme--Guichardet theorem \cite[Theorem~2.12.4]{BHV}, this
is equivalent to Kazhdan's property \textup{(T)}. To study the first
Betti numbers of finite covers we can restrict attention to a much
smaller family of linear parts, namely finite permutation representations.

\subsection*{From a curve to a point}
Let $G=\Mod(\Sigma_g)$ for a closed oriented surface $\Sigma_g$ and let $T_c$
be the right Dehn twist about a simple closed curve $c$. A fixed point
of $\widehat R_b(T_c)$ is a solution of
$$
                  (I-R(T_c))x=b(T_c).
$$
Whenever $I-R(T_c)$ is invertible, this singles out a point
\begin{equation}\label{centre}
                p_c=(I-R(T_c))^{-1}b(T_c)\in V .
\end{equation}
We call $p_c$ the \emph{centre} of the affine twist. It depends on
the cocycle as well as on the linear representation.

Suppose $f$ commutes with $T_c$. Then
$$
 \widehat R_b(T_c)\bigl(\widehat R_b(f)p_c\bigr)
   =\widehat R_b(f)\bigl(\widehat R_b(T_c)p_c\bigr)
   =\widehat R_b(f)p_c .
$$
By uniqueness, $\widehat R_b(f)p_c=p_c$. In other words, the centre
of one twist provides an origin for its entire centralizer. In coordinates
the same calculation for commuting $s,t\in G$ gives
\begin{equation}\label{commute}
                (I-R(t))b(s)=(I-R(s))b(t).
\end{equation}
In particular, if disjoint curves $c,d$ both have centres, then
$T_d$ commutes with $T_c$ and fixes $p_c$ in the affine action.
Uniqueness for $T_d$ gives $p_c=p_d$.

\subsection*{The change between four and five handles}
Consider the graph $\mathcal D_2(\Sigma_g)$ whose vertices are isotopy classes
of separating curves cutting off a subsurface of genus two. Join distinct
vertices if the curves can be made disjoint. Assume for the moment that
$I-R(T_c)$ is invertible for every vertex $c$. The preceding argument
makes $c\mapsto p_c$ constant on each connected component. Moreover,
conjugation transports the unique fixed point, so
\begin{equation}\label{transport}
 T_{f(c)}=fT_cf^{-1}
 \quad\Longrightarrow\quad
 p_{f(c)}=\widehat R_b(f)p_c .
\end{equation}
If the graph is connected, all the centres coincide with a point $p$.
Equation~\eqref{transport} then gives $\widehat R_b(f)p=p$ for
\emph{every} $f\in G$. This last step uses equivariance and requires
no generation statement for separating twists.
To see when connectivity holds, arrange the handles in a row. In the
following schematic each circle denotes a handle, each horizontal link a
connecting twist, and each vertical stroke a separating curve.
\begin{center}
\setlength{\unitlength}{1pt}
\resizebox{\linewidth}{!}{\begin{picture}(410,60)
\small
\color{ink}
\linethickness{.75pt}
\put(18,27){\line(1,0){120}}
\put(220,27){\line(1,0){160}}
\newcommand{\handlemark}[2]{\put(#1,27){\color{white}\circle*{17}}\put(#1,27){\circle{18}}\put(#1,27){\makebox(0,0){\scriptsize #2}}}
\handlemark{18}{1}\handlemark{58}{2}\handlemark{98}{3}\handlemark{138}{4}
\handlemark{220}{1}\handlemark{260}{2}\handlemark{300}{3}\handlemark{340}{4}\handlemark{380}{5}
\color{pine}
\linethickness{1.4pt}
\put(78,13){\line(0,1){28}}
\put(280,13){\line(0,1){28}}
\put(320,13){\line(0,1){28}}
\put(78,49){\makebox(0,0){$J$}}
\put(280,49){\makebox(0,0){$J_L$}}
\put(320,49){\makebox(0,0){$J_R$}}
\color{ink}
\put(78,3){\makebox(0,0){\footnotesize $m_2$ crosses the cut}}
\put(300,3){\makebox(0,0){\footnotesize Each bridge misses a cut}}
\end{picture}}
\end{center}

In genus four, two disjoint cuts of type $2+2$ would cobound an annulus
and hence represent the same vertex. The graph has no edges. In genus
at least five the cuts enclosing the first two and the last two handles
are disjoint and distinct. They belong to a single component. Each
standard Lickorish generator is supported on one handle or joins
consecutive handles, so it fixes at least one of these two vertices.
The whole group therefore preserves their component. Transitivity on
the vertices proves connectivity.

We have proved that $H^1(\Mod(\Sigma_g);V)=0$ for $g\ge5$ under the
invertibility hypothesis above. In genus four the graph leaves room
for distinct centres. Section~\ref{g4} exhibits two such centres and
computes their displacement. The absence of edges alone would give
no existence result.
\subsection*{What the finite set remembers}
A finite-index subgroup $P$ gives a transitive $G$-set $G/P$ with a chosen
point. Its stabilizer is $P$ and the permutation kernel is
$\bigcap_g gPg^{-1}$. Shapiro's lemma turns characters of $P$ into
cocycles with coefficients in $\C[G/P]$. In particular, for a normal
subgroup $N$ with finite quotient $Q=G/N$ and a complex $Q$-module $L$,
restriction gives
\begin{equation}\label{multiplicities}
 H^1(G;L)=\Hom_Q(H_1(N;\C),L),\qquad
 b_1(N)=\sum_{L\in\operatorname{Irr}(Q)}
            (\dim L)\dim H^1(G;L).
\end{equation}
Indeed, positive-degree cohomology of $Q$ vanishes in characteristic zero.
The first isomorphism has a direct affine interpretation. For $n\in N$,
the linear part on $L$ is the identity, so $n$ acts by translation by
$b(n)$. These translations add under multiplication in $N$ and are
unchanged by a change of origin. Thus $b|_N$ is a homomorphism depending
only on $[b]$, and $b(fnf^{-1})=R(f)b(n)$, where $R$ denotes the action
on $L$. We call the vectors $b(n)$ the \emph{periods} of the action.

An irreducible constituent $L$ of multiplicity one accounts for $\dim L$ dimensions. To
calculate the Betti number one must also control every other summand.
In genus four we do this by allowing an arbitrary auxiliary representation
in a single calculation.

When $R(T_c)=\lambda I$ with $\lambda\ne1$, conjugating the homothety about $p_c$ gives a useful form of the period identity.
\begin{equation}\label{displacement}
 b([f,T_c])=(1-\lambda)(p_{f(c)}-p_c),\qquad
 [f,T_c]=fT_cf^{-1}T_c^{-1}.
\end{equation}

The commutator acts linearly as the identity. The formula follows by composing two homotheties of reciprocal ratios with centres $p_{f(c)}$ and $p_c$.

\section{The finite linear part and two Torelli elements}\label{input}
We spell out the input from \cite[Sections~2--6]{YangFour} and the elementary
matrix calculations used below. Write
$K=\Q(\zeta)$, $V_K=(K^3)^{\otimes4}$ and $V=V_K\otimes_K\C$.
On a single handle, with indices in $\F_3$, put
$$
 A e_j=e_{j+1},\; C e_j=\zeta^{-j}e_j,\quad
 D e_j=\zeta^{j(j-1)}e_j,\quad
 B=\frac{I+A+\zeta A^2}{1-\zeta^2},\quad u=e_0-\zeta e_1.
$$
Here $e_0,e_1,e_2$ are the standard basis vectors. A subscript $i$ on an operator places it in the $i$th tensor factor and acts as the identity elsewhere. Set $e_x=e_{x_1}\otimes\cdots\otimes e_{x_4}$ for $x\in\F_3^4$. We write $C$ for the clock and $B$ for the right-twist matrix.
The Lickorish twists $d_i,q_i$ act by $D_i,B_i$. The twist $m_i$
joining handles $i,i+1$ acts by
$M_i e_x=\zeta^{f(x_i-x_{i+1})}e_x$ with $f(s)=s(s+1)$.
We use the Humphries system
$$
      d_1,\ q_1,\ m_1,\ q_2,\ m_2,\ q_3,\ m_3,\ q_4,\ d_2 .
$$
Set $m=m_2$. For the $2+2$ cut around handles $1,2$ write $J$ for
its twist. It commutes with all the displayed twists except $m$.
Among the other eight, only $q_2,q_3$ fail to commute with $m$, and
both braid with it. The remaining $d_3,d_4$ commute with both $J,m$.

For $d_3,d_4$, which lie outside the displayed system, the same diagonal matrices follow from the intertwining identity of \cite[(4.2)]{YangFour}. The lifts agree up to scalar by irreducibility of the Heisenberg action, recalled below. The trace of $D$ is nonzero, and conjugacy to $d_1$ fixes the scalar. In particular these conventions agree with \cite[Fig.~1 and Table~1]{YangFour}.
The chain identities $(DB)^6=I$ and
$[(D\otimes I)(B\otimes I)M_1(I\otimes B)]^{10}=\zeta^2 I$
on one and two handles, together with the chain relation \cite[Proposition~4.12]{FarbMargalit}, give $R|_{\K_4}=\chi I$, where $\lambda=\zeta^2$ and $\chi(k)=\lambda^{\mathfrak d_4(k)}$. Indeed $\mathfrak d_4$ has values $3$ and $4$ on the two types of twists. In particular $R(J)=\lambda I$.
In Yang's normalization $b_Y$ vanishes on $J$ and on all displayed
generators except $m$, with
$$
 b_Y(m)=(\zeta-1)w_*,\qquad
 w_*=u\otimes e_1\otimes e_0\otimes u,\qquad b_Y([m,J])=-3w_*.
$$
Write $Q=R(G)$, $H=\langle A_i,C_i\rangle$ and $Z=\langle\zeta I\rangle$. The relations $[A_i,C_j]=\zeta^{\delta_{ij}}I$ show that $Z$ is the centre of $H$. The normal forms $\zeta^k\prod_i A_i^{s_i}C_i^{t_i}$ with $k,s_i,t_i\in\F_3$ are distinct, as one sees by applying them to the tensor basis. Thus $|H|=3^9$.
Put $S=\Sp_8(\F_3)$. The quotient $Q/H\cong S$ acts as $\Sp_8(\F_3)$ on
$E=H/Z=H_1(\Sigma_4;\F_3)$ with its commutator pairing. The map $G\to S$ is the usual action on mod-three homology. We identify the classes of $A_i,C_i$ with $a_i,b_i$, respectively.
The $H$-module $V$ is irreducible since the clocks have distinct joint
eigenlines and the shifts permute them transitively.

Let $H_{\Z}=H_1(\Sigma_4;\Z)$ with symplectic basis $a_i,b_i$. Put
$\omega_i=a_i\wedge b_i$ and $\omega=\sum\omega_i$. Write $\langle a_i,b_j\rangle=\delta_{ij}$. The Johnson map
identifies
$$
 \I_4/\K_4=L_4=\bigwedge\nolimits^3 H_{\Z}/\{x\wedge\omega:x\in H_{\Z}\}
$$
equivariantly for the symplectic action \cite[Section~2.4]{PutmanJohnson}. The
contraction
$$
 \kappa(x\wedge y\wedge z)=
 \langle y,z\rangle x+\langle z,x\rangle y+\langle x,y\rangle z
$$
sends $x\wedge\omega$ to $3x$, so gives $\bar\kappa:L_4\to E$ modulo
three. Write $\tau$ for the Johnson homomorphism. The composite $\I_4\to H\to E$ factors through $L_4$ because separating twists act by scalars. We check its relation to $\bar\kappa\tau$ directly below. This is also the contraction underlying the calculation of \cite[Section~5]{YangFour}.

\begin{lemma}\label{words}
With the sign of $\tau$ fixed suitably, the words
$$
 P=(d_1q_1m_1)^4d_2^{-2},\qquad
 P'=\big((d_4q_4m_3)^4d_3^{-2}\big)^{-1}
$$
belong to $\I_4$, commute with $m,J$, and satisfy
$$
 \begin{array}{c|cc}
     &P&P'\\ \hline
 R(\cdot)e_x&\zeta^{x_2-1}e_x&\zeta^{x_3}e_x\\
 \tau(\cdot)& b_2\wedge\omega_1&b_3\wedge\omega_4 .
 \end{array}
$$
\end{lemma}
\begin{proof}
For the first word, a regular neighbourhood of the three-chain
$d_1,q_1,m_1$ is a torus with two boundary curves. Its complement
in the first two handles with one boundary is a pair of pants.
The disjoint nonseparating curve underlying $d_2$ is parallel to one
of the two chain boundaries. The three-chain relation therefore gives
a genus-one bounding pair. Its common class is $\pm b_2$ and the
handle between the curves has basis $a_1,b_1$ modulo the common class.
The bounding-pair formula gives the first Johnson value up to sign.
The same reasoning applies on the right.

For the matrices fix the neighbouring index $j$ and vary the outer
index $a$. Put $F_j^L=\operatorname{diag}_a\zeta^{f(a-j)}$ and
$F_j^R=\operatorname{diag}_a\zeta^{f(j-a)}$. Multiplying the three by
three matrices gives scalar fourth powers
$$
 \begin{array}{c|ccc}
 j&0&1&2\\\hline
 (DBF_j^L)^4&\zeta^2&1&\zeta^2\\
 (DBF_j^R)^4&1&\zeta^2&\zeta^2
 \end{array}
$$
where the identity matrices are suppressed. Multiply by
$\zeta^{-2j(j-1)}$ and invert the right word. The resulting projective
operators are $C_2^{-1}$ and $C_3^{-1}$.

Choose the sign so that $\tau(P)=b_2\wedge\omega_1$. The equivariant map $L_4\to E$ just defined and $-\bar\kappa$ agree on this class, both giving $-b_2$. The symplectic translates of this class generate $L_4$ over $\Z$. Indeed they include all $v_i\wedge\omega_j$ with $i\ne j$, where $v_i$ is a basis vector on handle $i$. They also span the wedges on three distinct handles, by subtracting $v_i\wedge v_j\wedge w_j$ from $v_i\wedge v_j\wedge(w_j+v_k)$ for a symplectic pair $v_j,w_j$. Both pairs on the last two factors extend to integral symplectic bases fixing handle $i$. Thus the two maps agree throughout $L_4$. The image $-b_3$ for the second word determines the indicated relative sign. This also gives $R(\I_4)=H$ since the image maps onto $E$ and contains $Z$.
\end{proof}

\section{Three centres and the genus-four cover}\label{g4}

Put $G[3]=\ker(G\to S)$, where $S=\Sp_8(\F_3)$. Then $G[3]/N=H$ by Section~\ref{input}.

\begin{theorem}\label{thm}
For each finite-dimensional complex $S$-module $U$, inflated to $G$,
$$
 H^1(G;V\otimes U)\cong U^S.
$$
The map from right to left sends $v$ to the class of Yang's cocycle tensored with $v$. In particular, as complex $Q$-modules,
$$
 H_1(N;\C)\cong V\oplus\overline V.
$$
Consequently $b_1(N)=162$ and $\dim_{\C} H^1(G[3];V)=1$.
\end{theorem}

Andersen \cite[Proposition~2.7]{Andersen} calculates the contribution of the two isotypic summands for $V$ and $\overline V$ to the cohomology of a permutation module. To exclude every other contribution for $N$, we will first allow an arbitrary symplectic tensor factor and then use the action of the centre of $H$. This proof of Theorem~\ref{thm} is independent of the analysis of the weights of the Johnson lattice.

\subsection*{Three local fixed points}
We give an account of the affine lift of Fu and Yang \cite{FuSurface,YangFour,Yang}. We use the linear operators of Section~\ref{input} throughout. Write $G_g^\partial$ for the mapping class group with one boundary component fixed pointwise. The diagram below records the Humphries generators for $G_4^\partial$ in the conventions of \cite[Figure~3 and Lemma~9.6]{Yang}. The two vertices to the right of the dashed line are the added generators. Only the twist $m_2$ at the highlighted vertex will move the origin.
\begin{center}
\begin{tikzpicture}[x=1.45cm,y=0.88cm,thick]
\draw[ink] (1,0)--(8,0) (4,0)--(4,1);
\foreach \i/\lab in {1/d_1,2/q_1,3/m_1,4/q_2,5/m_2,6/q_3,7/m_3,8/q_4}{
 \filldraw[fill=white,draw=ink] (\i,0) circle (3pt);
 \node[below=4pt,ink] at (\i,0) {$\lab$};}
\filldraw[fill=white,draw=ink] (4,1) circle (3pt);
\node[above=3pt,ink] at (4,1) {$d_2$};
\fill[copper] (5,0) circle (3.4pt);
\draw[copper,densely dashed,thin] (6.5,-.7)--(6.5,1);
\node[anchor=east,ink,font=\small] at (6.38,.68) {genus three};
\node[anchor=west,ink,font=\small] at (6.62,.68) {new twists};
\end{tikzpicture}
\end{center}

On a single factor $K^3$ the matrices $D$ and $B$ act by $\zeta^2$ on $K e_2$ and $\ker(A-\zeta^2 I)$ respectively, and by $1$ on their orthogonal complements. Indeed, the polynomial defining $B$ takes values $1,1,\zeta^2$ at $1,\zeta,\zeta^2$. In particular
$$
 DAD^{-1}=AC,\qquad BCB^{-1}=CA^{-1},\qquad
 \ker(D-I)\cap\ker(B-I)=Ku.
$$
Here $C$ takes the $t$-eigenspace of $A$ to its $\zeta t$-eigenspace. These identities implement the automorphisms $a\mapsto ab$ and $b\mapsto ba^{-1}$ of the two generators on one handle.

Let $\pi=\pi_1(\Sigma_3)$ with generators $a_i,b_i$ and relator $\prod_i[a_i,b_i]=1$. Use $[a,b]=aba^{-1}b^{-1}$. Put $\rho(a_i)=A_i$, $\rho(b_i)=C_i$. Each commutator maps to $\zeta I$. Set $v=u^{\otimes3}\in(K^3)^{\otimes3}$. For each handle let the affine action $\alpha=(\rho,z)$ have centre $-\lambda_i v$, so on that handle
$$
 z(h)=(\rho(h)-I)\lambda_i v .
$$
The relator asks precisely for $\lambda_1+\zeta\lambda_2+\zeta^2\lambda_3=0$. Modulo adding a common constant, this leaves a line. Take $(1,-\zeta^2,0)$. Each handle has a unique centre since its commutator has no fixed direction. The three centres differ. The linear part on $(K^3)^{\otimes3}$ is absolutely irreducible by the same shift and clock argument as for the four-handle representation.

\subsection*{Intertwiners}
An affine automorphism $P$ implements $f\in\operatorname{Aut}(\pi)$ if $P\alpha(h)P^{-1}=\alpha(f(h))$ for all $h\in\pi$. Such a map, when it exists, is unique. A centralizer element has scalar linear part by irreducibility and fixes all three centres, hence is the identity. The handle twists have linear intertwiners $D_i,B_i$ since they fix $v$. For the twist $m_k$ joining consecutive handles, we use the following elementary observation.

\begin{lemma}
Two commuting affine isometries with the same unitary linear part $T$ and with nonempty fixed sets coincide.
\end{lemma}
\begin{proof}
The difference of their translations lies in $\ker(I-T)$ by commutation and in $\operatorname{im}(I-T)$ by existence of fixed points. The two spaces are orthogonal.
\end{proof}

\smallskip\noindent\emph{The joining twist.} Call the two handles $(a,b),(c,d)$ and put $\theta=cd^{-1}c^{-1}b$. The bridge sends $a$ to $a\theta$ and fixes $d,aba^{-1},ac$ and the outside handle. In particular $b\mapsto\theta^{-1}b\theta$ and $c\mapsto\theta^{-1}c$, as in \cite[(6)]{Yang}. For the outside coefficient $\nu$, move the origin to $-\nu v$ and rescale so the first of the two remaining coefficients is $1$. The other is $-\zeta^2$ by the relator. Indeed after subtracting $\nu$ from each coefficient one has $(\lambda_k-\nu)+\zeta(\lambda_{k+1}-\nu)=0$. Suppress the common outside tensor $u$ in translations, and put
$$
 s=u\otimes u,\qquad
 (\rho(a),\rho(b),\rho(c),\rho(d))=(A,C,A',C')
$$
where $A',C'$ act on the second handle and the unprimed operators on the first. Write $E_j$ for the span of $e_{xy}$ with $x-y=j$ and $P_j$ for its orthogonal projection, acting trivially on outside factors. The outside handle now acts linearly, commuting with the operators on the pair. We claim that $M=I+(\zeta^2-1)P_1$ implements the bridge in these coordinates.

First $M$ commutes with the images of $d,aba^{-1},ac$. Their linear parts are $C',\zeta C,AA'$, preserving $E_1$ and its orthogonal complement. For the first two words the only support index of $s$ in $E_1$ is $(1,0)$, where both operators are the identity. For the third word,
$$
 z(ac)=-(I+\zeta A+\zeta^2 AA')s,\qquad P_1z(ac)=0 .
$$
Indeed $P_1s=-\zeta e_{10}$, $P_1As=e_{10}+\zeta^2 e_{21}$ and $P_1AA's=-\zeta e_{21}$. Thus the three translations lie in $\ker(M-I)$.

\smallskip\noindent\emph{The crossing generator.} The two identities
$$
 [a,b][c,d]=(aba^{-1})\theta^{-1}d^{-1},\qquad
 a\theta a^{-1}=(ac)d^{-1}(ac)^{-1}(aba^{-1})
$$
show that $M$ also commutes with $\alpha(\theta)$ and $\alpha(a\theta a^{-1})$. Indeed the product of the two commutators is the inverse outside commutator by cyclic permutation of the relator. Its image is scalar linear in the chosen origin. Consequently
$$
 J_0=\alpha(a)^{-1}M\alpha(a)M^{-1}
 \quad\text{commutes with}\quad \alpha(\theta).
$$
They have the same linear part
$$
 A^{-1}MAM^{-1}=\zeta^{-1}(C')^{-1}C=\rho(\theta).
$$
On $E_0,E_1,E_2$ the eigenvalues are $\zeta^2,\zeta,1$. The translation of $J_0$ is $A^{-1}(M-I)z(a)$, which lies in $E_0$ since $A^{-1}E_1=E_0$. The translation of $\alpha(\theta)$ has no $E_2$ component. Indeed, in $\theta=(cd^{-1}c^{-1})b$ the two factors have diagonal linear parts $\zeta^{-1}(C')^{-1}, C$ and their respective handle centres. At $(0,1)$, the only support index of $s$ in $E_2$, both linear parts act trivially. Both maps therefore have fixed points. The lemma gives $J_0=\alpha(\theta)$, precisely the missing identity for $a$.

Returning to the initial coordinates gives the intertwiner $(M_k,\nu(M_k-I)v)$. The Lickorish twists generate $G_3^\partial$, acting on $\pi$ after capping by a marked disk. By uniqueness the intertwiners form an affine representation $\Psi$. On point pushes it contains $\alpha(\pi)$, since $\alpha(h)$ implements conjugation by $h$. Thus $\Psi$ has no global fixed point. Only the twist $m_2$ moves the origin. Its translation is
$$
 w=(M_2-I)v\in Ku\otimes Ke_1\otimes Ke_0,\qquad w\ne0.
$$

\subsection*{A fourth handle and the capping map}
On the old generators apply the homomorphism
$$
 (P,b)\longmapsto(P\otimes I,b\otimes h),\qquad 0\ne h\in K^3 .
$$
These old generators are supported on a three-handle subsurface, as in \cite[Figure~3]{Yang}. Assign $(M_3,0)$ and $(B_4,0)$ to $m_3,q_4$. In Wajnryb's presentation \cite[Theorem~1]{Waj}, the two relations in addition to the Artin relations involve only the old generators. The linear parts already satisfy the full presentation by the construction of $R$. All new braid relations have zero translations on both sides. The new commutations reduce to the requirement that $M_3$ and $B_4$ fix $w\otimes h$. Since the third tensor factor of $w$ is supported on $e_0$, this means
$$
 h\in\Span_K(e_0,e_1)\cap\ker(B-I)=Ku .
$$
Taking $h=u$ gives a representation $\Phi$ of $G_4^\partial$. Its only nonzero translation on the displayed generators is
\begin{equation}\label{translation}
 (M_2-I)u^{\otimes4}=(\zeta-1)w_* .
\end{equation}

To see that this descends to $G$, recall that its linear part is the pullback of $R$. The disc-pushing kernel of $G_4^\partial\to G$ thus acts by translations. A lift of the push along any simple nonseparating loop is a product $T_{c_0}T_{c_1}^{-1}$ for two disjoint nonseparating curves bounding a pair of pants with the boundary. Each of the two affine twists is conjugate to $(D_1,0)$ and has order three. Their quotient has order dividing three, so its translation must vanish. Such lifts of a standard generating set, together with the central boundary twist, generate the kernel by the Birman exact sequence. The remaining translation is invariant under $R$, hence zero since $R(J)=\zeta^2 I$. This recovers the cocycle $b_Y$ with the normalization of Section~\ref{input}.

\subsection*{Two centres and one period}
Let $c$ be the curve defining $J$, separating the first two handles from the last
two. Write $\widehat R=(R,b_Y)$. Since $R(J)=\zeta^2I$ and
$b_Y(J)=0$, the affine twist $\widehat R(J)$ has the unique centre
$p_c=0$. Every Lickorish generator except $m=m_2$ commutes with $J$,
so each fixes this origin. The middle twist moves it. Indeed,
\eqref{transport} and \eqref{translation} give
$$
        p_{m(c)}=\widehat R(m)p_c=b_Y(m)=(\zeta-1)w_*\ne0 .
$$
The two separating twists $T_c$ and $T_{m(c)}$ have the same scalar
linear part and different centres. Hence they cannot have a common
fixed point, and \eqref{commonorigin} already gives $[b_Y]\ne0$.

To see the corresponding period, take any $f\in G$. The affine twist
about $f(c)$ acts by $x\mapsto p_{f(c)}+\zeta^2(x-p_{f(c)})$.
Composing it with the inverse twist about $c$ cancels the linear parts. Thus
$[f,J]=fJf^{-1}J^{-1}=T_{f(c)}T_c^{-1}$ lies in $N$. Its translation
vector is
\begin{equation}\label{period}
 \begin{aligned}
 b_Y([f,J])&=(1-\zeta^2)(p_{f(c)}-p_c)=(1-\zeta^2)b_Y(f),\\
 b_Y([m,J])&=(1-\zeta^2)(\zeta-1)w_*=-3w_* .
 \end{aligned}
\end{equation}
The displacement $p_{f(c)}-p_c$ is independent of the origin. In arbitrary
coordinates it equals $b_Y(f)+(R(f)-I)p_c$ by \eqref{transport}.
The last equality in the first line uses our choice $p_c=0$.

The restriction $b_Y|_N$ is a
homomorphism into $V_K$ and conjugation by $G$ acts on its values through
$Q$. Their rational span is stable under $\zeta I$, hence is a $K$-space.
The clocks have distinct simultaneous eigenlines and the shifts permute
them transitively, so $V_K$ is irreducible under $H$. Equation~\eqref{period}
now gives the surjection
\begin{equation}\label{surj}
 H_1(N;\Q)\ \longrightarrow\ V_K .
\end{equation}
This recovers Yang's lower bound. The two steps that follow prove that
there is no kernel in \eqref{surj}.

\section{Symplectic tensor factors}\label{upper}
\begin{theorem}\label{symplectictwist}
For every finite-dimensional complex $\Sp_8(\Z)$-module $U$, viewed as a $G$-module, the map
$$
 U^G\longrightarrow H^1(G;V\otimes U),\quad v\longmapsto [b_Y\otimes v]
$$
is an isomorphism.
\end{theorem}
\begin{proof}
Write $U_s$ for the linear action of $s\in G$ on $U$ and $L_s=R(s)\otimes U_s$. Since $J$ acts trivially on integral homology, $L_J=\zeta^2 I$. For an arbitrary cocycle $b$ with these coefficients, moving the origin to
$(1-\zeta^2)^{-1}b(J)$ gives the unique representative with $b(J)=0$.
Equation~\eqref{commute} now gives $b(s)=0$ whenever $s$ commutes with
$J$. Thus the entire normalized cocycle is determined by $t=b(m)$.
If $s$ centralizes both $J$ and $m$, applying \eqref{commute} a second
time gives
\begin{equation}\label{fix} L_s t=t.\end{equation}

The words $P,P'$ of Lemma~\ref{words} are Torelli elements centralizing $J$ and $m$. They act trivially on $U$, so the two diagonal matrices of that lemma force the middle indices to equal $1,0$, respectively. Thus
\begin{equation}\label{slice}
 t=\sum_{a,d\in\F_3} e_a\otimes e_1\otimes e_0\otimes e_d\otimes v_{ad},
 \qquad v_{ad}\in U.
\end{equation}

\smallskip\noindent\emph{The two braid relations.}
For $q=q_2,q_3$, expand $b(mqm)=b(qmq)$ and use $b(q)=0$. This gives
$$
 t+(L_m-I)L_q t=0.
$$
Fix $a,d$ and write $v=v_{ad}$. All entries of $B$ are nonzero, and its diagonal entry is $\alpha=(1-\zeta^2)^{-1}$. In $L_qt$ just one of the middle indices varies. When it differs from its value in \eqref{slice}, $f(x_2-x_3)=0$, so the off-support coefficient of the braid equation yields
$$
 (U_m-I)U_qv=0 .
$$
At the original index pair $(1,0)$ the same equation is
$$
 v+\alpha(\zeta^2 U_m-I)U_qv=0.
$$
Substituting the first relation into the second gives $U_qv=v$, and then $U_mv=v$. Thus $q_2,q_3,m$ act trivially on all the coefficients $v_{ad}$.

\smallskip\noindent\emph{Invariance of the coefficient space.}
Let $W\subseteq U$ be the span of these nine coefficients, equivalently the image of the contraction map $V^*\to U$ defined by $t$. For each of the remaining six Humphries generators $s$, equation \eqref{fix} gives $(R(s)\otimes U_s)t=t$. Since $R(s)$ is invertible, $U_s W=W$. The preceding braid calculation supplies invariance for the other three generators. Hence $W$ is a $G$-submodule. The nonseparating twist $q_2$ acts trivially on $W$. Its conjugates generate $G$ because the Humphries generators are all twists about nonseparating curves. Therefore $W\subseteq U^G$.

It remains to count the possible values of $t$ in $V\otimes U^G$. It is fixed by $d_1,q_1,d_4,q_4$. On one outer handle $\operatorname{Fix}D\cap\operatorname{Fix}B=\C u$. Indeed $D$ removes $e_2$, and the $e_2$ coordinate in $(B-I)(a e_0+b e_1)=0$ forces $b=-\zeta a$. Direct substitution gives $Bu=u$. Consequently
$$
 t\in (u\otimes e_1\otimes e_0\otimes u)\otimes U^G .
$$
This proves the upper bound. Yang's normalized cocycle takes the value $(\zeta-1)w_*$ on $m$ and vanishes on the other eight generators and on $J$. Tensoring it with every element of $U^G$ attains all allowed values. Uniqueness of the normalization proves injectivity.
\end{proof}

\section{From twisted cohomology to the full Betti number}\label{betti}
\begin{proof}[Proof of Theorem~\ref{thm}]
For $U$ inflated from $S$, Theorem~\ref{symplectictwist} gives the first assertion since $U^G=U^S$.
The regular representation $U=\C[S]$ has a one-dimensional fixed subspace. The tensor identity for induction gives
$$
  V\otimes\C[S]\cong\operatorname{Ind}_{G[3]}^G (V|_{G[3]}).
$$
For finite index, induction and coinduction agree. Shapiro's lemma and the first part of the theorem therefore give
$$
  \dim H^1(G[3];V)=\dim H^1(G;V\otimes\C[S])=1.
$$

Put $X=H_1(N;\C)$. Since $G[3]/N=H$ is finite, inflation--restriction identifies $H^1(G[3];V)$ with $\Hom_H(X,V)$. Thus $V|_H$ occurs in $X|_H$ exactly once. Since $X$ is defined over $\mathbb Q$, the same holds for $\overline V|_H$.

It remains to account for all other constituents of $X|_H$. The finite Heisenberg group $H$ has $3^8$ distinct linear characters inflated from $H/Z$. The modules $V|_H$ and $\overline V|_H$ are irreducible and inequivalent, with respective central characters $\zeta$ and $\zeta^2$. Irreducibility also follows directly since the four clocks have distinct joint eigenlines and the shifts act transitively on them. The identity
$$
   3^8+2\cdot81^2=3^9=|H|
$$
exhausts the possible irreducibles. To exclude the linear characters, set $P=R^{-1}(Z)$. Every separating twist lies in $P$ by the chain calculations, so $P$ contains the Johnson kernel. Putman's Corollary~C \cite{PutmanAb} yields $H_1(P;\C)=0$. Since $P/N=Z$ is finite, $H_1(P;\C)\cong X_Z\cong X^Z$. This rules out every linear character at once. It follows that $\dim X=81+81=162$.

The surjection \eqref{surj} is therefore a $Q$-equivariant rational
isomorphism. The two embeddings of $K$ give $X\cong V\oplus\overline V$
as a $Q$-module, as asserted in Theorem~\ref{thm}.
\end{proof}

\begin{corollary}\label{symplecticrefinements}
Let $\Gamma\le G$ have finite index and contain $\I_4$. Then inclusion induces an isomorphism
$$
 H_1(N\cap\Gamma;\Q)\longrightarrow H_1(N;\Q).
$$
In particular $b_1(N\cap\Gamma)=162$.
\end{corollary}
\begin{proof}
Write $B_0=G[3]\cap\Gamma$ and $P=N\cap\Gamma$. As $B_0$ contains $\I_4$ and $R(\I_4)=H$, we have $B_0/P=H$. The permutation module $U=\C[G/B_0]$ factors through $\Sp_8(\Z)$ because $\I_4$ is normal and contained in $B_0$. Thus Shapiro's lemma and Theorem~\ref{symplectictwist} give
$$
 \dim H^1(B_0;V)=\dim H^1(G;V\otimes U)=\dim U^G=1.
$$
As above this gives multiplicity one for both nonlinear irreducibles of $H$ in $H_1(P;\C)$. The preimage of $Z$ in $B_0$ contains $\K_4$ since $\K_4\le\I_4$ and $R(\K_4)=Z$. Hence \cite[Corollary~C]{PutmanAb} again excludes all linear characters. We obtain $b_1(P)=162$. The asserted map is surjective by transfer, hence an isomorphism.
\end{proof}

\section{Periods and intermediate covers}\label{intermediate}
Theorem~\ref{thm} identifies all rational characters of $N$.
There is an integral statement even though the calculation does not
determine torsion in the abelianization.

\begin{proposition}\label{integral}
Let $\Lambda=b_Y(N)$ and $\OO=\mathbb Z[\zeta]$. Then
$N_{\rm ab}/\mathrm{tors}\cong\Lambda$ and $\Lambda$ is free of rank $81$
over $\OO$. The $G$-conjugates of $[m,J]$ generate a subgroup of the free
abelianization of index dividing $3^{81}$.
\end{proposition}
\begin{proof}
The rational isomorphism \eqref{surj} gives the first assertion since
$V_K$ is torsion-free. The lattice is finitely generated, stable under
$\zeta I$, and torsion-free over the Euclidean ring $\OO$. Its rank follows
by extending scalars to $K$. Write $\Lambda'=\Span_{\mathbb Z}b_Y(G)$.
The identity $R(g)b_Y(h)=b_Y(gh)-b_Y(g)$ makes $\Lambda'$ a $Q$-module.
Only $m$ contributes on the generators, so $\Lambda'=\mathbb Z[Q]b_Y(m)$.
Now \eqref{period} gives
$$
 (1-\zeta^2)\Lambda\ \subseteq\
 \mathbb Z[Q]b_Y([m,J])=(1-\zeta^2)\Lambda'\ \subseteq\ \Lambda .
$$
The outer index is $3^{81}$ since $\OO/(1-\zeta^2)$ has order three.
\end{proof}

\begin{corollary}\label{inter}
For $N\le P\le G$ put $L=P/N\le Q$. Then
$$
                 b_1(P)=2\dim_\C V^L .
$$
If $b_1(P)>0$, its normal core in $G$ equals $N$. In particular $N$ is the
only normal subgroup in this interval with positive first Betti number.
\end{corollary}
\begin{proof}
Transfer identifies $H_1(P;\C)$ with the $L$-coinvariants of $H_1(N;\C)$.
Averaging identifies coinvariants with invariants. The core of $L$ in $Q$
fixes $V^L$ pointwise. Its own fixed space is $Q$-invariant, hence is all
of $V$ if $V^L\ne0$. Faithfulness forces this core to be trivial.
\end{proof}

For $N\le P\le G[3]$ we have $L\le H$. If $L\cap Z\ne1$ the fixed space is
zero. Otherwise $L$ embeds in the symplectic space $E=H/Z$ as an isotropic
subspace of dimension $k\le4$. Every noncentral element of $H$ is conjugate
to its product with $\zeta I$, so its trace is zero. Averaging the character
gives $\dim V^L=81/3^k$. Each value occurs by taking the first $k$ clocks. Put $A_k=\langle C_1,\ldots,C_k\rangle$ for $1\le k\le4$.
$$
\begin{array}{c|ccccc|c}
 L & 1 & A_1 & A_2 & A_3 & A_4 & Z \\ \hline
 b_1(P)&162&54&18&6&2&0
\end{array}
$$
In particular, passing from the linear kernel to the projective kernel is
a degree-three quotient of covers on which all rational periods disappear.

\section{Least index among the intermediate covers}\label{least}
Andersen \cite[pp.~19--20]{Andersen} computes the orbit size of the vector used below. Our aim is to prove minimality and uniqueness among intermediate covers, allowing
arbitrary subgroups of $Q$. The restriction to this finite quotient is
essential to the conclusion.

\begin{theorem}\label{min}
Among $N\le P\le G$ with $b_1(P)>0$, the least index $[G:P]$ is
$$
 6\cdot 81\prod_{j=1}^4(3^j+1)=44\,634\,240 .
$$
Equality holds precisely for the conjugates of
$P_w=R^{-1}(\Stab_Q(w))$, with $w=e_0^{\otimes4}$. One has $b_1(P_w)=2$.
\end{theorem}
\begin{proof}
\textit{Counting the orbit of a vector.}
The four clocks fix exactly the line $\C w$ pointwise. Hence
$V^{\Stab_Q(w)}=\C w$. For every Lagrangian in $E$, its preimage in $H$
has $81$ simultaneous eigenlines. This follows for the clock Lagrangian
from the tensor basis and for all others by symplectic transitivity.
Different Lagrangians give disjoint sets of lines, since elements
preserving a common line have trivial scalar commutator. The shifts act
transitively on the clock eigenlines. Thus the orbit of $\C w$ has size
$81\prod_{j=1}^4(3^j+1)$. Here the number $n_d$ of Lagrangians in dimension
$2d$ satisfies $n_d=(3^d+1)n_{d-1}$ by counting pairs of a Lagrangian and
a line in it.

The stabilizer of $\C w$ acts on the line by roots of unity in $K$,
so its scalar image has order at most six. It contains $\zeta$ and
$-\zeta$, the latter by the one-factor identity
$A^2(DB)^3 e_0=-\zeta e_0$. This proves the stated index.

\smallskip\noindent
\textit{The intersection with the Heisenberg group.}
Let $L=P/N$ fix a nonzero vector. Then $L\cap Z=1$. Put
$A_0=(L\cap H)Z/Z\subset E$, $r=\dim_{\F_3}A_0$, and let $B_0$ be the
image of $L$ in $S$. The space $A_0$ is isotropic and $B_0$ stabilizes it.
As $|L\cap H|=3^r$, we have
\begin{equation}\label{index}
 [G:P]=3^{9-r}[S:B_0].
\end{equation}
If $r=4$, the fixed vector spans one of the eigenlines just counted.
Thus $L$ lies in a conjugate of $\Stab_Q(w)$, with equality necessary
for the minimum. For $r=2,3$ the number of isotropic $r$-planes is
$$
 \prod_{j=0}^{r-1}\frac{3^{8-2j}-1}{3^{r-j}-1},
$$
by choosing an ordered isotropic basis and dividing by the number of bases.
Transitivity and \eqref{index} give lower bounds $652\,775\,760$ and
$669\,513\,600$, respectively.

\smallskip\noindent
\textit{Excluding two large symplectic images.}
Suppose $r=0$ or $1$. We claim that $B_0$ cannot be transitive on the
nonzero vectors of $A_0^\perp/A_0$. Choose $0\ne v\in V_K^L$, possible
by solving linear equations over $K$. For $x\in E$ choose a lift $h_x\in H$
and put $c_x=\langle h_xv,v\rangle/\|v\|^2\in K$ in the standard unitary
structure. Modifying a lift multiplies $c_x$ by a cube root of unity.
The $81^2$ operators $h_x$ are an orthogonal basis of $\End V$ of squared
Hilbert--Schmidt norm $81$, by the trace calculation above. Parseval
applied to the rank-one orthogonal projection onto $\C v$ gives
$$
                 \sum_{x\in E}|c_x|^2=81 .
$$
On $A_0$ the moduli are one. Outside $A_0^\perp$ conjugation by an
element of $L\cap H$ forces them to be zero. On $A_0^\perp$ the coefficients
are constant up to cube roots on cosets of $A_0$ and along $B_0$-orbits,
by multiplication by $L\cap H$ and conjugation by $L$, respectively.
Transitivity would therefore give
$$
 |c_x|^2=\frac{81-3^r}{3^{8-r}-3^r}
         =\frac{1}{3^{4-r}+1}\quad (x\in A_0^\perp\setminus A_0).
$$
Moreover $-x$ and $x$ would have equivalent coefficients. Taking inverse
lifts gives $\overline{c_x}/c_x\in\langle\zeta\rangle$. Multiplication by
a suitable cube root then puts $c_x$ in $K\cap\mathbb R=\Q$. Neither
$1/82$ nor $1/28$ is a rational square. This proves the claim.

For $r=0$, $B_0$ is proper in $S$. Its image in $\operatorname{PSp}_8(3)$
is proper too, since $S$ is perfect. The least proper subgroup index there
is $(3^8-1)/2=3280$ by \cite[Table~4]{GMPS}. For $r=1$, the line parabolic
has index $3280$ and maps onto $\Sp_6(\F_3)$ on $A_0^\perp/A_0$.
An index at most two inside the parabolic would still map onto this
group, which is generated by elements of order three. This contradicts
the claim. In both cases \eqref{index} is at least $3^9\cdot3280$,
strictly larger than the proposed minimum.
\end{proof}

\begin{corollary}\label{new}
If $P\le G$ has index less than $44\,634\,240$, then
$b_1(P\cap N)\ge162+b_1(P)$.
\end{corollary}
\begin{proof}
Theorem~\ref{min} gives $H^1(PN;\Q)=0$. The restrictions of
$H^1(P;\Q)$ and $H^1(N;\Q)$ to $P\cap N$ are injective by transfer.
A class in both images comes from a character of $N$ fixed by $P$,
by injectivity on $N$. Such characters descend from $PN$ by
inflation--restriction for $PN/N$. Thus the images intersect trivially.
\end{proof}
Any cover of smaller degree with positive first Betti number would therefore contribute additional periods on a common finite cover.

\begin{remark}
The accompanying \texttt{cover/check\_matrices.py} verifies the handle and chain identities of Section~\ref{input}, the scalar fourth powers of Lemma~\ref{words}, the half-turn on $e_0$, and the index computations in Theorem~\ref{min}. The arithmetic is exact in $\Q[z]/(z^2+z+1)$.
\end{remark}

\section{The Albanese map and cup products}\label{geometry}
Denote by $\M_{g,n}$ the moduli stack of smooth curves of genus $g$ with $n$ ordered marks and by $\Mb_{g,n}$ its stable compactification. We omit $n$ when it is zero. Let $Y=\mathcal T_4/N$, where $\mathcal T_4$ denotes Teichm\"uller space.
Since $N\le G[3]$, the group is torsion-free \cite[Theorem~6.9]{FarbMargalit}.
Thus $Y$ is a smooth variety and a classifying space for $N$. Let $X_0$
be the normalization of the coarse space $\Mb_4$ in this finite cover,
and let $X\to X_0$ be a $Q$-equivariant smooth projective resolution with
simple normal crossings boundary, unchanged over $Y$. We use rational
cohomology for coarse spaces and identify it with the rational cohomology
of the corresponding finite-isotropy stacks.

\begin{theorem}\label{alb}
The inclusion $Y\hookrightarrow X$ induces an isomorphism on rational
first homology. As an unpolarized complex abelian variety,
$$
 \Alb(X)\cong(\C/\mathbb Z[\zeta])^{81}.
$$
The Albanese image has dimension nine and the Albanese map is quasi-finite
on $Y$. The variety $X$ is of general type.
\end{theorem}
\begin{proof}
\textit{Boundary periods.}
In a local chart of the stable-curve compactification, the complement of
the boundary has commuting meridians about the nodes. After a finite
power these act by twists about disjoint curves. The cover is locally
dominated by adjoining roots of the smoothing parameters, since the
local permutation image is finite. The normalization is therefore locally
a finite quotient of a smooth chart, allowing also the finite automorphism
group of the stable curve. This is the local model used in
\cite[Lemma~4.2]{Yang}.

A meridian about a boundary divisor of $X$ maps, after taking a power,
to a product of commuting twist powers. Taking a further power puts
each factor in $N$. Each such factor dies in $H_1(N;\Q)$ by
\cite[Theorem~A]{PutmanAb}. The map on fundamental groups induced by
$Y\hookrightarrow X$ is onto with kernel normally generated by these
meridians, by transversality. This proves the first assertion.

\smallskip\noindent
\textit{The period lattice.}
Use the left action on cohomology by inverse pullback.
Theorem~\ref{thm} and duality give $H^1(X;\C)\cong V\oplus\overline V$.
The two irreducibles are exchanged by complex conjugation and distinguished
by the central character. The $Q$-stable space $W=H^{1,0}(X)$ must be
one of them. In particular $\dim W=81$ and the central generator acts on
the tangent space of $\Alb(X)$ by a primitive cube root of unity. Its
period lattice is thus free of rank $81$ over $\OO$. An $\OO$-basis spans
the complex tangent space because the lattice spans it over $\mathbb R$.
It is consequently a complex basis, proving the asserted isomorphism.

\smallskip\noindent
\textit{Dimension of the image.}
Write $a:X\to A=\Alb(X)$ for an Albanese map. The action on $A$ is
affine, with the translations accounting for the choice of base point.
The map factors through $X_0$. Indeed, lift the rational map $X_0\dashrightarrow A$
to a local smooth uniformizing ball. It is defined off a set of complex
codimension at least two by normality and properness. The complement in
the ball is simply connected by transversality, so the map lifts to the
universal cover of $A$. Hartogs extension and uniqueness give an invariant
extension to the ball and hence a map on $X_0$.

It follows that there is a nonconstant morphism
$\bar a:\Mb_4=X_0/Q\to A/Q$. Here $a$ is nonconstant since it pulls
back all holomorphic one-forms, and the two quotient maps are finite.
Pulling back an ample divisor of $A/Q$ gives a nontrivial nef divisor $D$.
By Gibney--Keel--Morrison \cite[Theorem~0.9]{GKM}, $D$ is big and its
exceptional locus lies in the boundary. Thus the image has dimension
$3\cdot4-3=9$, and a positive-dimensional fibre meeting $\M_4$ is
impossible. Both assertions lift along the finite quotient maps.

\smallskip\noindent
\textit{The Gauss map.}
For a smooth point of $a(X)$ translate its tangent plane to $T_0A$.
If the resulting Gauss map had positive-dimensional general fibres, a
general plane would contain the tangent space of a positive-dimensional
abelian subvariety. Indeed, take the closure of a positive-dimensional
irreducible component of a fibre. Differences of its points generate
an abelian subvariety, and sufficiently many sums of these differences
dominate it. Differentiating at general points gives the containment.
There are only countably many abelian subvarieties, by their rational
homology subspaces. Since an irreducible complex variety cannot be covered
by countably many proper closed subsets, one fixed nonzero tangent space
would lie in every general plane. The intersection of all such planes
is $Q$-invariant, contradicting irreducibility of $T_0A$ and $9<81$.
The Gauss map is therefore generically finite. Its Pl\"ucker coordinates
pull back to wedges of nine translation-invariant one-forms, giving a subsystem of
the canonical system with nine-dimensional image. This proves bigness
of $K_X$.
\end{proof}

\begin{theorem}\label{cup}
The cup product on the open cover is injective in degree two,
$$
 \bigwedge\nolimits^2 H^1(N;\Q)\ \lhook\joinrel\longrightarrow\
 H^2(N;\Q).
$$
Consequently $b_2(N)\ge13\,041$. On the compactification we have
$h^{2,0}(X)\ge3240$ and $h^{1,1}(X)\ge6561$.
\end{theorem}
\begin{proof}
\textit{Four summands.}
Keep $W=H^{1,0}(X)$. The operators indexed by $H/Z$ form a basis of
$\End W$ as in Theorem~\ref{min}, also for the conjugate representation.
Conjugation by $H$ acts on these lines by the distinct characters given by
the commutator pairing. The symplectic group permutes all the nontrivial
characters transitively. Hence $\End W=\C I\oplus\End_0 W$ with the
traceless part irreducible. The trace pairing gives
$$
 \dim\End_Q(W^{\otimes2})
   =\dim\bigl((\End W)^{\otimes2}\bigr)^Q=2 .
$$
The symmetric and exterior squares are therefore irreducible. In particular
the source of the complexified cup product decomposes as
\begin{equation}\label{blocks}
 \bigwedge\nolimits^2 W\ \oplus\ \bigwedge\nolimits^2\overline W\
 \oplus\ \C I\ \oplus\ \End_0 W .
\end{equation}
Here $W\otimes\overline W=\End W$ via a $Q$-invariant Hermitian metric.
The first two summands have different nontrivial central characters,
so the entire decomposition is multiplicity-free.

\smallskip\noindent
\textit{A square which survives on the open cover.}
For an orthonormal basis $\alpha_1,\ldots,\alpha_{81}$ of $W$, write
$\Omega=\mathrm i\sum_j\alpha_j\wedge\overline{\alpha_j}$.
This is pulled back from an invariant positive form on $A$. Up to a
positive scalar its class is the pullback of the divisor $D$ used above.
Indeed the ample bundle pulled back from $A/Q$ has a translation-invariant
positive representative on $A$, preserved by $Q$ by uniqueness. The
invariant Hermitian form is unique up to scalar by irreducibility.

Write $D=a_0\lambda_{\rm H}-\sum_{i=0}^2 b_i\delta_i$, where $\lambda_{\rm H}$ is the Hodge class and $\delta_i$ are the boundary classes indexed by the topological type of the node. Here $i=0$ denotes a nonseparating node.
The proof of \cite[Theorem~0.9, case $n=0$]{GKM} gives $a_0\ne0$ for
a nontrivial nef divisor. Write $\kappa_d$ for the pushforward of $\psi^{d+1}$ under the universal curve, where $\psi$ is the first Chern class of the cotangent line at the variable point. On $\M_4$ we have $12\lambda_{\rm H}=\kappa_1$ and
$$
       \kappa_1^2=\kappa_{1,1}-\kappa_2
         =\left(\frac{35}{3}-1\right)\kappa_2\ne0 .
$$
Here $\kappa_{1,1}$ is the pushforward of $\psi_1^2\psi_2^2$ under the proper morphism forgetting both marks, restricted over $\M_4$. Forgetting them successively gives the first
identity by the pullback formula for $\kappa_1$. The second and the
nonvanishing of the top class follow from the socle and top intersection
theorems in cohomology recalled in \cite[Sections~1.1--1.2]{BSZ}. In their notation the coefficient for $(k_1,k_2)=(1,1)$ is $7!\cdot5!!/(6!\cdot3!!\cdot3!!)=35/3$.
Transfer from the finite orbifold cover $Y\to\M_4$ now gives
\begin{equation}\label{square}
                         [\Omega|_Y]^2\ne0 .
\end{equation}

\textit{Testing the summands.}
The trivial summand maps to a nonzero multiple of $[\Omega|_Y]$.
If either exterior square in \eqref{blocks} mapped to zero, then
$[\Omega|_Y]^2$ would vanish, by moving the holomorphic factors together
in each term.
If $\End_0W$ were killed, all classes
$[\mathrm i\alpha_j\wedge\overline{\alpha_j}]|_Y$ would be equal.
Each has square zero, again contradicting \eqref{square}. Thus cup product
is nonzero on each irreducible and hence injective. The same follows on
$X$ by restriction. The dimensions are $\binom{162}{2}$,
$\binom{81}{2}$ and $81^2$, respectively.
\end{proof}

\begin{corollary}\label{quotients}
Every homomorphism from $N$ to a free group has cyclic image.
Every torsion-free nilpotent quotient of $N$ is abelian.
\end{corollary}
\begin{proof}
A noncyclic free image would give two independent characters with zero
cup product. For the other assertion, dualizing Theorem~\ref{cup} gives
a surjection $H_2(N;\Q)\to H_2(N_{\rm ab};\Q)$. The five-term homology
sequence for abelianization gives
$(\gamma_2 N/\gamma_3 N)\otimes\Q=0$, where $\gamma_j$ denotes the lower
central series. The associated graded Lie algebra is generated in degree
one, so all higher pieces vanish rationally. In a finitely generated
nilpotent quotient the commutator subgroup therefore has a finite series
with finite factors. It is trivial if the quotient is torsion-free.
\end{proof}
In particular $N$ surjects onto $\mathbb Z^{162}$ and admits no surjection
onto a closed surface group of genus at least two, since such a group
surjects onto a free group of rank two. This leaves the question of free
quotients of further finite-index subgroups open here.

\section{Central lifts in Morita covers}\label{cyclic}
Write $B'=[B,B]$ and use the convention $\gamma_1B=B$, $\gamma_{j+1}B=[B,\gamma_jB]$. We first prove an integral statement for a general group, denoted by $K$ in the next two arguments.
\begin{theorem}[Central lifts]\label{thm:lifts}
Let $d:K\twoheadrightarrow A$ be an abelian quotient, $D=\ker d$, $K_L=d^{-1}(L)$ for $L\le A$, and $E=K/[D,D]$. For $a\in A$ consider a nonempty family $\mathcal C\subseteq d^{-1}(a)$. Join $x,y\in\mathcal C$ when
$$
 d(C_K(x)\cap C_K(y))=A .
$$
Suppose this graph is connected and the centralizers of its vertices together generate $K$. Then every member of $\mathcal C$ maps to the centre of $E$. Let $B$ be generated by all $a$ admitting such a family. For every $L\le A$,
$$
 \gamma_j(K_L)=\gamma_j(K_{L+B})\quad(j\ge2)
$$
as subgroups of $K$.
\end{theorem}
\begin{proof}
Conjugation on $D^{\rm ab}$ factors through $A$. For an edge, $xy^{-1}$ represents an $A$-fixed class since the common centralizer maps onto $A$. Thus the images of the two vertices differ by a central element of $E$. By connectivity all images have the same centralizer, which contains the images of all the given centralizers, hence all of $E$.

Consequently $B\subseteq d(Z(E))$, with the descended map denoted by the same letter. Modulo $D'$ the larger group is the product of the smaller group and a central subgroup. As $D'\le K_L'$, the two commutator subgroups are equal. Also $K_{L+B}$ acts trivially on $K_L^{\rm ab}$ and hence on every lower central quotient of $K_L$, because these are generated by iterated brackets in degree one. Induction now gives the equalities. Indeed, if the two $j$th terms are equal, then $[K_{L+B},\gamma_j K_L]\le\gamma_{j+1}K_L$, which gives the induction step. Compare the theory of ab-exact extensions in \cite{SuciuAb}.
\end{proof}

\begin{corollary}[The closed Morita tower]\label{cor:morita}
Let $g\ge3$. Use Morita's invariant character on the closed Johnson kernel, normalized to have image $\Z$. Write $\K_g(n)=d^{-1}(n\Z)$ with $d=\mathfrak d_g$, including $\K_g(0)=\ker d$. Then, for all $n\ge0$ and $j\ge2$,
$$
 \gamma_j\K_g(n)=\gamma_j\K_g(\gcd(n,m_g)),\qquad
 m_4=3,\quad m_g=1\ (g\ne4).
$$
\end{corollary}
\begin{proof}
For a twist $T_h$ cutting off genus $h$ one has
$$
 d(T_h)=h(g-h)/\gcd(g-1,2(g-2)),
$$
see \cite[before Theorem~3.1]{FaesMassuyeau} for the unnormalized character. The values for $h=1,2$ are coprime, and for $g=3$ type two is also type one.

Use all cuts of type one, and also all cuts of type two when $g\ge5$, taking the types separately. Each disjointness graph is connected. For $g\ge2h+1$ the cuts around the first and last $h$ handles are disjoint. The standard Lickorish twists on single handles and consecutive pairs each preserve at least one of these two cuts. Their component is therefore $G_g$-invariant. Transitivity gives connectivity. For two disjoint cuts of type one take the outer boundary of their tori joined by a band. For two disjoint cuts of type two use a one-handle cut inside a side. The common centralizer therefore contains twists of the two coprime degrees. Every separating twist commutes with some vertex of the chosen type, by taking the cut in a larger side or using the curve itself. Separating twists generate the Johnson kernel. Theorem~\ref{thm:lifts} now gives the assertion, since $d(T_1)=3$ in genus four.
\end{proof}

\begin{lemma}\label{deck}
Put $M=H_1(\D_g;\Z)$. If $s\in\K_g$ has Morita degree one and $T$ denotes conjugation by $s$ on $M$, then $T^{m_g}=I$ for the exponent of Corollary~\ref{cor:morita}.
\end{lemma}
\begin{proof}
By the proof of the corollary, $m_g$ has a central lift in $\K_g/\D_g'$. This lift and $s^{m_g}$ act identically on $M$, since conjugation by $\D_g$ is trivial there.
\end{proof}

Since $\K_g(n)=\D_g\rtimes\langle s^n\rangle$ for $n\ge1$, we obtain
\begin{equation}\label{cyclicH}
 H_1(\K_g(n);\Z)\cong\Z\oplus M/(T^n-I)M .
\end{equation}
For $g\ne4$ this identifies $M$ with a direct summand of $H_1(\K_g;\Z)$ and proves Theorem~\ref{tower}. For $g=4$ the group $M$ is finitely generated by taking $n=3$ and applying \cite{CEP} to the ambient Johnson kernel.
\begin{theorem}[A universal period for a cyclic quotient]\label{thm:universal}
Suppose $K\triangleleft G$, $d:K\twoheadrightarrow\Z$ is $G$-invariant, and $D=\ker d$. Suppose a positive integer $m$ has a central lift in $K/D'$. Set $M=H_1(D;\Q)$ and let $T$ act on $M$ by conjugation by $s\in K$ of degree one. Then $T^m=I$. Put $e=m^{-1}\sum_{i=0}^{m-1}T^i$ and $M_*=(I-e)M$. For every $D\le P\le G$ with $[PK:P]$ finite there is a natural decomposition
$$
 H_1(P;\Q)\cong H_1(PK;\Q)\oplus (M_*)_P .
$$
Here the subscript denotes coinvariants for conjugation.
\end{theorem}
\begin{proof}
The central lift gives $T^m=I$. Since $[G,K]\subseteq D$, the operator $T$ commutes with $G$ on $M$. In additive notation on $M$ put
$$
 \beta(g)=(I-T)^{-1}(I-e)\,[g,s]_{\rm ab}.
$$
The inverse is on $M_*$. In $M$ one has $[gh,s]_{\rm ab}=g[h,s]_{\rm ab}+[g,s]_{\rm ab}$ and $[u,s]_{\rm ab}=(I-T)[u]$ for $u\in D$. Thus $\beta$ is a $G$-cocycle, restricting to $I-e$ on $D$. Changing $s$ to $us$ for $u\in D$ adds a coboundary. Projecting $\beta|_P$ to coinvariants splits the map from $(M_*)_P$ to $H_1(P;\Q)$ induced by inclusion.

Indeed $P$ is normal in $PK$, with finite cyclic quotient generated by $sP$. By transfer the map $H_1(P;\Q)\to H_1(PK;\Q)$ identifies the target with the coinvariants of this cyclic action. Its kernel is spanned by the classes of $[p,s]$ for $p\in P$, all from $M$. The image of $eM$ is invariant, and that of $M_*$ is killed by cyclic averaging. Applying the complement of the averaging projection shows that the whole kernel comes from $M_*$. The homology map induced by $P\hookrightarrow PK$, together with the projection defined by $\beta$, gives the claimed isomorphism.
\end{proof}

\subsection*{Why the two questions meet in genus four}
In $\K_4/[G,\K_4]$ every twist of each type has the same image. The
lantern relation on a sphere with four one-holed tori attached gives
$4[T_1]=3[T_2]$. Thus this abelian group is a quotient of $\Z$.
The surjection $\mathfrak d_4$ gives
\begin{equation}\label{morquot}
                 \K_4/[G,\K_4]\cong\Z,\qquad \D_4=[G,\K_4].
\end{equation}
Recall $\lambda=\zeta^2$ and $\chi(k)=\lambda^{\mathfrak d_4(k)}$ on $\K_4$. In particular
$\chi(T_1)=1$ and $\chi(T_2)=\lambda$. Our aim is to prove
$$
             \dim H^1(\K_4;\C_\chi)=
             \dim H^1(\K_4;\C_{\bar\chi})=81 .
$$

\section{Rigidity of the cubic character}\label{rigidity}
\begin{theorem}\label{rigid}
Let $W$ be any finite-dimensional complex $G$-module on which $\K_4$
acts by $\chi I$. Then the map
$$
 \Hom_G(V,W)\longrightarrow H^1(G;W),\qquad
                      F\longmapsto [F b_Y]
$$
is an isomorphism. The conjugate statement holds for $\bar\chi$.
\end{theorem}
When the extra tensor factor is symplectic, two Torelli elements
pin down the middle indices of the cocycle. In general each weight
of the Johnson lattice can shift those indices. The two braid relations
will force all shifts to factor through the eight-dimensional
contraction modulo three.

\subsection*{Normalizing at the cut}
First take $W=V\otimes U$ where $U$ is any finite-dimensional
representation of $G/\K_4$. Write $U_s$ for the action of $s$ on $U$ and $L_s=R(s)\otimes U_s$. Since
$L_J=\lambda I$, each class has a unique representative $b$ with
$b(J)=0$. Its values vanish on the centralizer of $J$. Thus it is
determined by $t=b(m)$. In particular
\begin{equation}\label{twoequations}
  L_P t=L_{P'}t=t,\qquad
  t=L_qt-L_m L_qt\quad(q=q_2,q_3).
\end{equation}
The last equations are the cocycle identities for $mqm=qmq$.

When $U$ is trivial on $\I_4$, Theorem~\ref{symplectictwist} shows that these values are exactly the multiples of $w_*$ with coefficients in $U^G$. In this case $\Hom_G(V,V\otimes U)=U^G$ by $R(\I_4)=H$ and Schur's lemma. We now reduce the general case to this one.
\subsection*{Allowing the full Johnson lattice}
Decompose $U$ into simultaneous generalized weight spaces $U_\eta$
for the abelian group $L_4$. Write $\eta:L_4\to\C^\times$ and
$(s\eta)(v)=\eta(s^{-1}v)$, so $U_s U_\eta=U_{s\eta}$.
Let $t_\eta$ be the corresponding projection of $t$, and
$\mathcal S=\{\eta:t_\eta\ne0\}$. For $\eta\in\mathcal S$ the first
two equations of \eqref{twoequations} give
$$
 \eta(\tau P)=\zeta^{l_\eta},\qquad
 \eta(\tau P')=\zeta^{r_\eta},\qquad
 (x_2,x_3)=(A_\eta,B_\eta)=(1-l_\eta,-r_\eta)
$$
on the support of $t_\eta$, with $l_\eta,r_\eta\in\F_3$. Indeed the coefficients must be actual
eigenvectors of $U_P,U_{P'}$ with the indicated eigenvalues, even in
a generalized weight space.

\begin{lemma}\label{support}
The support $\mathcal S$ is $G$-invariant. Each of its weights
annihilates $b_3\wedge(\omega_1-\omega_4)$ and its symplectic orbit.
\end{lemma}
\begin{proof}
Project the $q_2$ braid equation to $U_\eta$ and view its terms as
three rows indexed by $x=x_2$, with the outer indices absorbed in
the coefficient vectors. The other middle index $x_3$ is the same
in each nonzero term since $q_2$ and $m$ fix $\tau P'$.
The three possible nonzero profiles, up to constant coefficients, are
\begin{equation}\label{profiles}
 \mathbf 1_{\{x=A_\eta\}},\quad
 \beta(x-a),\quad
 \zeta^{f(x-B_\eta)}\beta(x-a'),\qquad
 \beta(y)=\zeta^{2y(y-1)} .
\end{equation}
Here $a=A_{q_2^{-1}\eta}$ and $a'=A_{q_2^{-1}m^{-1}\eta}$
whenever the respective terms occur. The formula uses the columns
of $B$. If $t_\eta=0$, use the common $x_3$ of the nonzero terms
in place of $B_\eta$.

No two profiles are proportional. The last two have no zero entry,
and their ratio has a nonconstant quadratic exponent over $\F_3$.
Thus either all three terms vanish or all three occur. This remains
true with vector coefficients, since two independent scalar columns
give an injective map on the pair of coefficient vectors. For the $q_3$ equation vary $x_3$ instead. Now $q_3,m$ fix $\tau P$, and the two dense columns are multiples of $\beta(x_3-a)$ and $\zeta^{f(A_\eta-x_3)}\beta(x_3-a')$. Here one defines $a,a'$ with $B$ in place of $A$ and $q_3$ in place of $q_2$. Their ratio again has a nonconstant quadratic exponent.
Hence $\mathcal S$ is invariant under $q_2,q_3,m$. The other six
generators fix $t$, proving full invariance.

For $\eta\in\mathcal S$ the last two terms of \eqref{profiles} must
cancel with their coefficients on the two rows $x\ne A_\eta$. Their
ratio is therefore constant on those rows. Its exponent, up to a
constant, is $-x^2+(a'-a+2B_\eta-1)x$. The two rows sum to $-A_\eta$
in $\F_3$, whence
$$
               a'-a=1-A_\eta+B_\eta=l_\eta-r_\eta.
$$
With the chosen orientation the right twist about a curve of class $v$ sends $x$ to $x+\langle x,v\rangle v$. The curves of $q_2,m$ have classes $a_2,b_2-b_3$ up to sign. Hence $q_2 b_2=b_2-a_2$ and $m a_2=a_2+b_2-b_3$.
Using the definitions of $a,a'$ gives
$$
 \zeta^{a'-a}
   =\eta\big((1-m)q_2\tau(P)\big)
   =\eta\big((b_2-b_3)\wedge\omega_1\big).
$$
Comparing with $\zeta^{l_\eta-r_\eta}$ gives
$\eta(b_3\wedge(\omega_1-\omega_4))=1$. Invariance of the support
proves the claim for all translates. The finite check in \texttt{cover/check\_weights.py} enumerates the column pairs in both braid equations and the dimensions of the contraction quotient below.
\end{proof}

\subsection*{Removing the remaining weights}
For $s\in G$ and $\eta\in\mathcal S$ we know
$\eta(s\tau(P))^3=1$. By the proof of Lemma~\ref{words}, the translates of $b_2\wedge\omega_1$ generate $L_4$. Recall the difference
$$
 v_i\wedge v_j\wedge(w_j+v_k)-v_i\wedge v_j\wedge w_j ,
$$
for basis vectors $v_i,v_j,v_k$ on three distinct handles and $\langle v_j,w_j\rangle=1$ on handle $j$. Thus $\eta$ takes values in $\mu_3$.

In the quotient by the sublattice generated by the symplectic orbit in Lemma~\ref{support}, the class
$v_i\wedge\omega_j$ is independent of $j\ne i$. Both terms in the display equal $v_i\wedge\omega_l$ for the unused fourth handle $l$. For the first term, extend $v_j,w_j+v_k$ inside the sum of handles $j,k$ to a symplectic basis there while fixing handles $i,l$. This gives a translate of the same relation. Thus all mixed wedges vanish. The relation $v_i\wedge\omega=0$ makes
three times each remaining generator zero. Contraction maps the eight
remaining generators onto the standard basis of $E$. Thus every
$\eta\in\mathcal S$ factors through $\bar\kappa$.

To remove possible Jordan blocks let $U_0$ be the sum, over
$\eta\in\mathcal S$, of the \emph{ordinary} simultaneous eigenspaces
in $U_\eta$. The coefficients of $t$ lie in $U_0$. To see this, proceed weight by weight.
Let $D_\eta\subseteq U_\eta$ span the coefficients of $t_\eta$.
In the braid equation all three nonzero profiles have pairwise independent
pairs of columns. The kernel of their three-column matrix has dimension
one, and its generator has all coordinates nonzero. Thus the three
outer coefficient arrays are proportional, giving
$$
 D_\eta=U_q D_{q^{-1}\eta}
       =U_m U_q D_{q^{-1}m^{-1}\eta}\qquad(q=q_2,q_3).
$$
Together with the other six generators this makes
$\bigoplus D_\eta$ invariant under $G$. On it $U_P^3=I$ by the
eigenvector equations. The images of the conjugates of $P$ generate $L_4$,
so the action on this subspace factors through $L_4/3L_4$. This proves
the assertion about $U_0$.

Since $U_0$ is $G$-invariant, the whole normalized cocycle has values
in $V\otimes U_0$. On this tensor product the action of $\I_4$ factors
through $R(\I_4)=H$, and $Z$ acts by its original nontrivial character.
There is just one irreducible $H$-module with this central character,
namely $V$. Indeed the $3^8$ linear characters together with
$V,\Vbar$ exhaust $|H|=3^8+2\cdot81^2$. Evaluation gives a
$G$-isomorphism
$$
 V\otimes\Hom_{\I_4}(V,V\otimes U_0)\ \cong\ V\otimes U_0 .
$$
The Hom factor has the natural conjugation action, trivial on $\I_4$.
Apply Theorem~\ref{symplectictwist} to this Hom space. Its $G$-invariants are precisely the $G$-maps $V\to V\otimes U_0$. Evaluation sends the cocycles obtained by tensoring $b_Y$ with such maps to their composites with $b_Y$. This proves surjectivity for $V\otimes U$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{rigid}]
For general $W$ put $U=V^*\otimes W$. This is a $G/\K_4$-module.
The map $w\mapsto I_V\otimes w$ embeds $W$ in $V\otimes U$, with
equivariant retraction given by normalized trace. Embed a cocycle,
apply the tensor case, and retract. Injectivity follows immediately
from $b_Y([m,J])\ne0$, since coboundaries vanish on $[m,J]\in\K_4$
acting trivially on $W$, and every nonzero $G$-map from $V$ is injective.
\end{proof}

\section{The two nontrivial eigenspaces and the cover formula}\label{covers}
\begin{proof}[Proof of Theorem~\ref{tower} in genus four]
Recall that $\K_4(3)=\K_4\cap N$. Conjugation by $s$ with $\mathfrak d_4(s)=1$
has cube one on $H_1(\K_4(3);\C)$. The action of $\K_4$ there factors
through $\K_4/\K_4(3)$, which is central in $G/\K_4(3)$ by \eqref{morquot}.
Thus its $\lambda$-eigenspace $W$ is a $G$-module with $\K_4$ acting
by $\chi$. It is finite-dimensional by finite generation of $\K_4$.
The restriction of $b_Y$ to $\K_4(3)$ is an equivariant homomorphism.
It is nonzero on $[m,J]$ and so gives a surjection $W\to V$.

In the reverse direction, the equivariant projection
$H_1(\K_4(3);\C)\to W$ defines a class in $H^1(\K_4(3);W)^G$. It comes
from a class on $G$. Indeed restriction gives isomorphisms
$$
 H^1(G;W)\cong H^1(\K_4;W)^{G/\K_4}
          \cong H^1(\K_4(3);W)^G
$$
by inflation--restriction, first since $W^{\K_4}=0$ and then since
$\K_4/\K_4(3)$ is finite in characteristic zero. By Theorem~\ref{rigid}
the projection therefore factors through $b_Y$ by a map $V\to W$.
Coboundaries restrict to zero on $\K_4(3)$, so the factorization holds
as an equality of maps. This proves $W\cong V$.

The conjugate eigenspace is $\Vbar$ and the invariant part identifies
by transfer with $H_1(\K_4;\C)$. Thus inclusion and the two periods give
\begin{equation}\label{decomp}
 H_1(\K_4(3);\C)\cong H_1(\K_4;\C)\oplus V\oplus\Vbar .
\end{equation}
Equivalently, $H^1(\K_4;\C_\chi)$ consists exactly of the classes
$[\ell b_Y|_{\K_4}]$ with $\ell\in V^*$, and likewise for $\bar\chi$.
Finally, by Lemma~\ref{deck} and \eqref{cyclicH} the two extra
eigenspaces survive precisely for $3\mid n$. Passing from $\K_4(3)$ to
$\D_4$ removes the single summand coming from $\langle s^3\rangle$.
\end{proof}

\begin{remark}
For $n\ge 1$ one has $H_1(\K_g(n);\Z)\cong\Z\oplus M/(T^n-I)M$.
The second summand is constant for $g\ne 4$. In genus four it is $M$
if $3\mid n$ and $M/(T-I)M$ otherwise. This says nothing about the
size of the torsion in $M$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{centralcovers}]
By Shapiro's lemma compute $H^1(G;\C[G/P])$. Since $[G,\K_4]$ is normal
and contained in $P$, the action of $\K_4$ on the permutation module
is central. Decompose the module into summands on which $k\in\K_4$ acts
by $\nu^{\mathfrak d_4(k)}$, where $\nu$ is a root of unity. On the summand
$\nu=1$ the module is $\C[G/P\K_4]$ by taking orbit sums. Its first
cohomology vanishes by \cite[Corollary~C]{PutmanAb} and Shapiro's lemma.

If $\nu^3\ne1$, every genus-one separating twist has a unique affine
fixed point for any cocycle on this summand. Commutation identifies
the points of adjacent vertices and their graph is connected by the
proof of Corollary~\ref{cor:morita}. The common point is fixed by $G$ since
conjugation permutes the twists. Thus every cocycle is a coboundary.
The remaining summands have characters $\chi,\bar\chi$. By
Theorem~\ref{rigid} their contributions are the multiplicities of
$V,\Vbar$ in the permutation module. Frobenius reciprocity gives
$\dim V^P$ for each. For $P=N\cap\Gamma$ the hypothesis holds because
$R(\K_4)$ is scalar and $\Gamma\supseteq\K_4$. The formula for $P$ and
$N$ gives equality of dimensions, and restriction is injective by
transfer.
\end{proof}

\begin{remark}
Once \eqref{decomp} is known, the isomorphism in Theorem~\ref{rigid}
holds for arbitrary complex $G$-modules with the indicated scalar
action. Indeed the same two restriction maps identify $H^1(G;W)$
with $\Hom_G(H_1(\K_4(3);\C),W)$. Only the $\lambda$-summand can map
nontrivially to $W$.
\end{remark}

\subsection*{The centres of a lantern}\label{lanterncentres}
Attach four one-holed tori to a four-holed sphere. Its boundary twists
are affine identities, since one of them is $(d_1q_1)^6$ and all four
are conjugate. The three interior twists $J_i$ of a lantern, ordered
so that their product equals the product of the boundary twists,
are affine homotheties with ratio $\lambda$. Their centres satisfy
$$
                    p_1+\lambda p_2+\lambda^2p_3=0 .
$$
Choose the first two curves to be the cuts enclosing handles $12$ and $23$ in the standard row, joined by the corresponding bands. These curves meet twice, with algebraic intersection zero. The lantern relation gives a third interior curve with the displayed product order, choosing the appropriate resolution of the two crossings. The centre for $12$ is zero.
The centre for $23$ is fixed by $m$, since the joining twist is
supported on that side. As $b_Y(m)\ne0$, this centre is nonzero.
Hence the centres form an equilateral triangle in a complex affine
line. The product $J_2J_1^{-1}$ translates by
$(1-\lambda)(p_2-p_1)$, and conjugating by $J_1$ rotates this
translation through a third of a turn. This local picture explains
the order three. The dimension $81$ comes from the global rigidity
argument in Section~\ref{rigidity}.

This proves that the period three in Corollary~\ref{cor:morita} is sharp for $j=2$. Indeed $\K_4(3)$ acts by translations, hence $\K_4(3)'$ acts trivially. On the other hand $[J_2,J_1]$ translates by $(1-\lambda)^2(p_2-p_1)\ne0$.
\par\medskip\noindent\begin{minipage}{\linewidth}
\centering
\begin{minipage}[c]{0.43\linewidth}
\centering
\setlength{\unitlength}{1pt}
\resizebox{.87\linewidth}{!}{\begin{picture}(157,173)
\put(27,116){\color{pine!60}\qbezier(0,-103.923)(45,-77.942)(90,-51.962)}
\put(27,116){\color{pine!60}\qbezier(90,51.962)(90,0)(90,-51.962)}
\put(27,116){\color{ink}\linethickness{1.0pt}\line(1,0){60}}
\put(27,116){\color{ink}\linethickness{1.0pt}\qbezier(0,0)(15,-25.981)(30,-51.962)}
\put(27,116){\color{ink}\linethickness{1.0pt}\qbezier(60,0)(45,-25.981)(30,-51.962)}
\put(27,116){\color{pine}\thicklines\rotatebox{30}{\vector(1,0){103.923}}}
\put(27,116){\color{pine}\thicklines\vector(0,-1){103.923}}
\put(27,116){\color{ink}\circle*{5}}
\put(87,116){\color{ink}\circle*{5}}
\put(57,64.038){\color{ink}\circle*{5}}
\put(117,64.038){\color{pine}\circle*{3.5}}
\put(18,120){\makebox(0,0)[r]{\small $p_1$}}
\put(95,116){\makebox(0,0)[l]{\small $p_2$}}
\put(60,54){\makebox(0,0)[t]{\small $p_3$}}
\put(123,167){\makebox(0,0)[l]{\color{pine}\small $t$}}
\put(17,12){\makebox(0,0)[r]{\color{pine}\small $\lambda t$}}
\put(124,64){\makebox(0,0)[l]{\color{pine}\small $t+\lambda t$}}
\end{picture}}
\end{minipage}\hfill
\begin{minipage}[c]{0.53\linewidth}
\small
\textbf{\color{ink}The centres.}
Choose a coordinate with $p_1=0$, $p_2=1$ and
$\zeta=e^{2\pi\mathrm i/3}$. The third centre is $p_3=-\zeta$.
Each twist rotates through $-120^\circ$ around its centre.

\medskip
\textbf{\color{pine}The translations.}
Write $n=J_2J_1^{-1}$. Then $n$ translates by $t=1-\lambda$
and $J_1nJ_1^{-1}$ translates by $\lambda t$.
Identifying opposite sides of the parallelogram gives
$\C/(t\,\Z[\zeta])$. Its order-three rotation has three fixed
points, represented by the three vertices of the triangle.
\end{minipage}
\par\smallskip{\small This lattice is the translation subgroup of Lemma~\ref{cub:triangle}.}
\end{minipage}\par

\section{Finite covers with abelian Johnson image}\label{jcomm}

Here we use two inputs from the companion paper on the Johnson filtration. We state them so that the dependence of this section and the next is explicit.

\begin{theorem}[\cite{PaperI}, Theorem~B and Lemma~9.2]\label{commfinite}
For a closed surface of genus $g\ge3$, every subgroup between $\K_g'$ and $\K_g$ is finitely generated. The set
$$
 \mathcal V^1(\K_g)=\{\eta\in\Hom(\K_g,\C^\times):H^1(\K_g;\C_\eta)\ne0\}
$$
is a finite set of torsion characters. Moreover, for each separating twist $U$ about an essential curve and each finite-index subgroup $\Delta\le G_g$,
$$
 \Span_\C\{[\delta U\delta^{-1}]:\delta\in\Delta\}=H_1(\K_g;\C).
$$
\end{theorem}
\subsection*{One finite quotient for all abelian images of the Johnson kernel}
\begin{corollary}\label{abelianuniform}
For $g\ge3$ there is a normal finite-index subgroup $P_0$ of $G_g$
containing $\K_g'$ such that for every finite-index $P\le G_g$ with
$\K_g'\le P$ one has
$$
 H^1(P;\C)\cong H^1(P_0;\C)^P,\qquad
 b_1(P)\le b_1(P_0)\le b_1(\K_g')<\infty .
$$
In particular these first Betti numbers are governed by the finite
quotient $G_g/P_0$.
\end{corollary}
\begin{proof}
Restriction to $\K_g'$ is injective on $H^1(P;\C)$. Indeed, if a
character $\alpha$ of $P$ vanishes on $\K_g'$, its restriction to
$P\cap\K_g$ extends uniquely to a character $\beta$ of $\K_g$, by
extending from a finite-index subgroup of the abelianization. Uniqueness
makes $\beta$ invariant under $P$. Hence $pk\mapsto\alpha(p)+\beta(k)$
defines a character of $P\K_g$. Putman's vanishing theorem
\cite[Corollary~C]{PutmanAb} gives $\alpha=0$.

Choose a subgroup attaining the maximal first Betti number in the
family, possible by the bound just proved and Theorem~\ref{commfinite}.
Passing to its normal core preserves maximality by transfer and gives
$P_0$. For any $P$ as above, restriction from $P_0$ to $P_0\cap P$ is
an isomorphism in degree one by the same argument. It is $P$-equivariant.
Taking $P$-invariants and using transfer proves the formula.
\end{proof}

A more explicit reduction comes from the jump locus itself. Put
$L=\bigcap_{\eta\in\mathcal V^1(\K_g)}\ker\eta$. This is normal in
$G_g$ and has finite index in $\K_g$. For every $P$ in
Corollary~\ref{abelianuniform} restriction gives
$$
 H^1(PL;\C)\cong H^1(P;\C),\qquad
 b_1(P)\le
   \sum_{1\ne\eta\in\mathcal V^1(\K_g)}
   \dim H^1(\K_g;\C_\eta).
$$
Indeed $\K_g$ acts on $\C[G_g/P]$ through a finite abelian group.
The sum of the weight spaces outside the jump locus is $G_g$-stable.
Its first cohomology on $G_g$ vanishes by inflation--restriction,
since both its invariants and its first cohomology on $\K_g$ vanish.
Here the trivial character belongs to the locus by $\mathfrak d_g$. All the
remaining weights are trivial on $L$, so the inclusion
$\C[G_g/PL]=\C[G_g/P]^L\hookrightarrow\C[G_g/P]$ induces an
isomorphism on first cohomology. Shapiro's lemma gives the assertion
about restriction. Restriction from $PL$ to $\K_g'$ is injective by
Corollary~\ref{abelianuniform}. It factors through $H^1(L;\C)$.
The trivial $\K_g/L$-weight space there comes from $H^1(\K_g;\C)$
by transfer, so vanishes on $\K_g'$. Projection onto the remaining
weight spaces is therefore still injective on the image of $H^1(PL;\C)$.
The nontrivial weight
spaces have the displayed dimensions by Shapiro's lemma.

\begin{corollary}\label{gap}
For $g=4$ let $M_4$ be the maximum of $b_1(P)$ over finite-index
$P\le G$ containing $\K_4'$. Then
$$
                        M_4=162\quad\text{or}\quad M_4\ge282 .
$$
\end{corollary}
\begin{proof}
Choose the maximizing normal $P_0$ inside $N$ by intersection.
In $H^1(P_0;\C)$ the $\D_4$-invariants have dimension exactly $162$,
by transfer and Theorem~\ref{centralcovers} applied to $P_0\D_4$.
Any complementary $\K_4$-weight is nontrivial on $\D_4$.
Its orbit under $G$ has more than one element by \eqref{morquot}.
The smallest index of a proper finite-index subgroup of $G$ is $120$
by \cite[Theorem~0.1]{BGP}. The orbit therefore contributes at least
$120$ additional dimensions.
\end{proof}

\subsection*{Mixed cup products in genus four}
The orbit argument gives more information about the new classes in
the cubic cover. Let $\eta=\chi$ or $\bar\chi$ as in
Section~\ref{cyclic}. We use the identification of
$H^1(\K_4;\C_\chi)$ with $V^*$ by $\ell\mapsto[\ell\circ b_Y|_{\K_4}]$,
and its conjugate.
\begin{proposition}\label{mixedcup}
The mixed cup product
$$
 H^1(\K_4;\C)\otimes H^1(\K_4;\C_\eta)
       \longrightarrow H^2(\K_4;\C_\eta)
$$
is injective. Consequently the quotient of $H^2(\K_4(3);\C)$ by the
pullback of $H^2(\K_4;\C)$ contains a subspace of dimension
$162\,b_1(\K_4)$.
\end{proposition}
\begin{proof}
Take $\eta=\chi$. Let $U$ be the twist enclosing the first handle alone
and put $B_0=[m,J]$. Both $U$ and $B_0$ belong to $\K_4(3)$, and
they commute since the first handle cut misses the curves of $m$ and
$J$. The two-chain relation gives $b_Y(U)=0$, while
$v=b_Y(B_0)=-3w_*\ne0$. For $f\in G$ the conjugate pair still acts
trivially on the coefficient line. On the two-torus defined by this
pair the cup product of $\alpha$ and $\ell\circ b_Y$ evaluates as
$$
       \alpha(fUf^{-1})\,\ell(R(f)v),
$$
since the other term in the alternating product vanishes.
For a tensor in the kernel, the corresponding bilinear form on
$H_1(\K_4;\C)\times V$ thus vanishes at all such pairs of vectors.
Write $f=hn$ with $h\in G$ fixed and $n\in N$ varying. The second
vector remains $R(h)v$, while the first vectors span $H_1(\K_4;\C)$ by
Theorem~\ref{commfinite} applied to $N$. Varying $h$ now spans $V$ by
irreducibility. This proves injectivity. Complex conjugation treats
$\bar\chi$. The two images belong to the two distinct nontrivial deck
eigenspaces in degree two by Shapiro's lemma, proving the last assertion.
\end{proof}
\begin{corollary}\label{semisimplecubic}
For $\mathcal A_4=\K_4/\K_4'$, the two generalized weight spaces in
$H^1(\K_4';\C)$ corresponding to $\chi$ and $\bar\chi$ are both
semisimple of dimension $81$.
\end{corollary}
\begin{proof}
Take $B=H^1(\K_4';\C)\otimes\C_\chi$, a finite-dimensional $\mathcal A_4$-module
by Theorem~\ref{commfinite}. As $H^i(\mathcal A_4;\C_\chi)=0$ in every degree
(a central element acts by a nontrivial scalar), restriction identifies
$B^{\mathcal A_4}$ with $H^1(\K_4;\C_\chi)$. If the generalized trivial weight space
were larger than $B^{\mathcal A_4}$, commutativity would give $y\notin B^{\mathcal A_4}$
with $(a-1)y\in B^{\mathcal A_4}$ for every $a\in \mathcal A_4$. Indeed on that weight space
the augmentation ideal is nilpotent. The map $a\mapsto(a-1)y$
is a nonzero additive map, hence a tensor in
$H^1(\K_4;\C)\otimes V^*$.

With $U,B_0$ from the proof of Proposition~\ref{mixedcup}, set
$B_1=[J,B_0]\in\K_4'$. It commutes with $U$, and
$b_Y(B_1)=(\lambda-1)v\ne0$. For $a$ the class of $fUf^{-1}$,
the homomorphism $(a-1)y$ vanishes on $fB_1f^{-1}$ because
$\chi(fUf^{-1})=1$ and the elements commute. Thus our tensor vanishes on
$([fUf^{-1}],R(f)b_Y(B_1))$ for every $f\in G$. These tensors of
test vectors span the whole tensor product by the last argument in
Proposition~\ref{mixedcup}. This is a contradiction. Conjugation gives
the other weight space.
\end{proof}

\section{Unitary coefficients with abelian Johnson image}\label{unitary}

\begin{theorem}\label{unitarytheorem}
For $g\ge3$ the quotient $G_g/\K_g^\prime$ has property \textup{(T)}. In the remainder of the statement let $g\ge4$.
For any complex unitary $G_g$-module $W$, of arbitrary Hilbert dimension,
on which $\K_g'$ acts trivially, one has
$$
 H^1(G_g;W)\cong\Hom_{G_g}\big(H_1(P_0;\C),W\big)
$$
with $P_0$ as in Corollary~\ref{abelianuniform}. If $\D_g$ acts
trivially, the right side is $\Hom_G(V\oplus\Vbar,W)$ for $g=4$
and zero for $g\ge5$.
\end{theorem}
The distinction between the two conclusions is essential. A cocycle
for the full group can translate on the kernel of its linear part.
Property \textup{(T)} of the quotient only rules out classes that
descend to the quotient.

\begin{proof}
Put $B=G_g/\K_g'$ and $U=\I_g/\K_g'$. The group $U$ is nilpotent
modulo the finite torsion subgroup of $\K_g/\K_g'$. Indeed $[U,U]$
lies in this finitely generated abelian group, and further commutators
apply the augmentation ideal. Some power kills its complexification by
\cite[Corollary~3.5]{DHP} for $g\ge4$ and \cite[Theorem~C]{PaperI} for $g=3$. Write $\widetilde B,\widetilde U$ for the
quotients by that finite subgroup. By Chatterji--Morris--Shah
\cite[Theorem~1.2]{CMS}, relative property \textup{(T)} for
$(\widetilde B,\widetilde U)$ reduces to the pair obtained by killing
$[\widetilde U,\widetilde U]$.

The resulting normal subgroup $A_g=\widetilde U_{\rm ab}$ agrees modulo torsion
with the Johnson lattice $L_g=\I_g/\K_g$, by Johnson's abelianization theorem \cite{JohnsonIII}.
There is no invariant probability on $\mathbb P(\Hom(A_g,\mathbb R))$.
Indeed the symplectic transvections in a finite generating set act
unipotently. A recurrent projective point of a unipotent is fixed,
as is seen by taking the leading term of its polynomial orbit.
Poincar\'e recurrence would therefore give a line fixed pointwise by
all the generators. Yet $-I$ acts by $-1$ on this third exterior
power quotient and its dual.

This proves the required relative property by the spectral argument.
Otherwise the spectral measures on $\widehat{A_g}$ of almost invariant
unit vectors in a representation without $A_g$-fixed vectors would have
no atom at the identity, concentrate there, and be asymptotically
invariant in total variation by the spectral theorem. Projectivize
in a logarithm chart near the identity and take a weak limit. For
each generator the chart intertwines its action on a smaller
neighbourhood, so the limit would be an invariant probability.
Since $B/U=\Sp_{2g}(\Z)$ has property \textup{(T)}, the extension
criterion and invariance under finite kernels give property
\textup{(T)} for $B$ \cite[Section~1.7]{BHV}.

We now take $g\ge4$. Every finite-dimensional unitary representation of $B$ has finite
image. In its compact Lie closure the identity component is semisimple,
since the preimage of this component has finite index and hence finite
abelianization by property \textup{(T)}. The closure of the image of
$U$ is therefore finite, being solvable and normal. After dividing it
out we have a homomorphism from $\Sp_{2g}(\Z)$ to a compact Lie group.
The upper unitriangular subgroup of $\mathrm{SL}_3(\Z)$ embeds via
the standard block $\mathrm{GL}_g(\Z)\subset\Sp_{2g}(\Z)$. Its image
has nilpotent compact Lie closure, hence is virtually abelian. Thus a
nonzero power of its infinite-order central commutator is killed.
The Margulis normal subgroup theorem \cite[Ch.~VIII]{Margulis}
gives finite image.

For any cocycle $b$ on $G_g$ with values in $W$, the homomorphism
$b|_{\K_g'}$ spans a finite-dimensional invariant subspace by
Theorem~\ref{commfinite}. On its orthogonal complement the cocycle
descends to $B$ and is a coboundary by \cite[Theorem~2.12.4]{BHV}.
On the finite-dimensional subspace $E$ the action has finite image.
Put $P=P_0\cap\ker(G_g\to\mathrm U(E))$. By maximality and transfer,
$H_1(P;\C)\to H_1(P_0;\C)$ is an isomorphism. Inflation--restriction
identifies $H^1(G_g;E)$ with $\Hom_{G_g}(H_1(P_0;\C),E)$.
Consequently the $P_0$-fixed part of $W$ carries all classes. Applying
inflation--restriction to that part proves the asserted formula.

Finally if $\D_g$ acts trivially, replace $H_1(P_0;\C)$ by its
$\D_g$-coinvariants $H_1(P_0\D_g;\C)$ by transfer. In genus four we
may shrink $P_0$ inside $N$ by intersection, preserving maximality.
Here $\D_4\subseteq N$. Theorem~\ref{centralcovers} and transfer identify these coinvariants
with $H_1(N;\C)=V\oplus\Vbar$. In higher genus apply Shapiro to
$P_0\D_g$. The action of $\K_g/\D_g$ is central since $\mathfrak d_g$ is
invariant. The trivial eigenspace contributes zero by
\cite[Corollary~C]{PutmanAb}. For any nontrivial eigenvalue $\nu$,
$H^1(\K_g;\C_{\nu^{\mathfrak d_g}})=0$ by inflation--restriction for $\D_g$
and Lemma~\ref{deck}, since the deck action is trivial. Restriction
to $\K_g$ is injective on this summand, finishing the proof.
\end{proof}

\subsection*{Separating the Kazhdan subgroup from the periods}
Assume $g\ge4$ throughout this subsection. One further step gives a structural description. Write
$R_0=\K_g'$ or $\D_g$ and $E_0=G_g/[R_0,R_0]$. Thus the image of
$\K_g$ in $E_0$ is metabelian. In $E_0$ take $P$ to be the image of
$P_0$ in the first case. In the second case take the image of $N$ if
$g=4$, and $E_0$ itself otherwise.

\begin{theorem}\label{kazkernel}
The normal subgroup $L=\ker(P\to H_1(P;\Q))$ has property \textup{(T)}.
Thus $E_0$ has a normal Kazhdan subgroup with virtually abelian
quotient. In particular,
\begin{enumerate}
\item $G_g/\K_g''$ has property \textup{(T)} if and only if $b_1(P_0)=0$.
\item $G_g/\D_g'$ has property \textup{(T)} for $g\ge5$.
In genus four the kernel of the \emph{affine} representation
$(R,b_Y)$ modulo $\D_4'$ has property \textup{(T)}, and every
finite-index subgroup $M\le G_4/\D_4'$ satisfies $b_1(M)=2\dim V^M$.
\end{enumerate}
\end{theorem}
\begin{proof}
Put $A=R_0/[R_0,R_0]$ and $B=E_0/A$. By
Theorems~\ref{commfinite} and~\ref{unitarytheorem}, $A$ is finitely
generated and $B$ has property \textup{(T)}. Every finite-dimensional
unitary representation of a finite-index subgroup of $B$ has finite
image by induction and the proof above. Among finite-index subgroups
containing $A$, the subgroup $P$ maximizes $b_1$. Indeed their
preimages in $G_g$ contain $R_0$ and all their characters kill
$[R_0,R_0]$. Apply Corollary~\ref{abelianuniform} for $R_0=\K_g'$
and Theorem~\ref{unitarytheorem} with Shapiro for $R_0=\D_g$.

Let $A_0$ be the common kernel in $A$ of all finite-orbit real linear
forms. The action on $A/A_0$ is finite, by taking a basis of the span
of these forms. No nonzero form on $A_0$ has finite orbit. Otherwise
pass to a finite-index subgroup of $B$ fixing it and acting trivially
on $A/A_0$. The differences between translates of any extension to $A$
and that extension define a homomorphism into $\Hom(A/A_0,\mathbb R)$,
which vanishes by property \textup{(T)}. Thus the extension has finite
orbit, a contradiction.

There is no invariant probability on $\mathbb P(\Hom(A_0,\mathbb R))$.
Indeed choose a projective subspace of least dimension with positive
mass. Its translates intersect in null sets unless equal, so its
stabilizer has finite index. On the underlying vector space that
stabilizer acts through a relatively compact group. To see this,
absolute determinants are one by finite abelianization. Any unbounded
sequence of matrices, divided by their norms, would have a subsequence
converging to a nonzero singular matrix. Almost every line for the
restricted measure lies outside its kernel. Its projective images
would then converge into the proper image subspace, contradicting
invariance of the restricted measure and minimality.
A relatively compact linear action is unitarizable after complexification
and therefore has finite image here. This contradicts the absence of
finite-orbit forms.

Each real character of $P$ restricts on $A$ to a finite-orbit form,
so $A_0\subseteq L$. Moreover $LA$ has finite index in $P$ as $P/A$
has finite abelianization. Let $L_1$ be the kernel of the action of
$L$ on $A/A_0$. It has finite index in $L$, contains $A_0$ and maps
onto a finite-index subgroup of $B$. Such a subgroup still preserves
no projective probability as above, by averaging over cosets. The
spectral argument therefore gives relative property \textup{(T)} for
$(L_1,A_0)$.

Every real character of $L_1$ vanishes on $A_0$ by relative property
\textup{(T)}. It extends to $L_1A$ by extending its restriction on
$L_1\cap A$ to $A$, since $[L_1,A]\subseteq A_0$ ensures compatibility.
But $L_1A$ has finite index in $P$ and contains $A$. By maximality
and transfer the extension comes from $P$, so it vanishes on $L_1$.
Thus $L_1/A_0$ is a central extension of a finite-index subgroup
of $B$ by a finitely generated abelian group and has no real
characters. In particular it has finite abelianization. Serre's theorem
\cite[Theorem~1.7.11]{BHV} gives property \textup{(T)} for $L_1/A_0$.
Relative property \textup{(T)} now gives property \textup{(T)} for
$L_1$ and hence for $L$.

Here $L$ is normal in $E_0$, being characteristic in the normal
subgroup $P$. The first claims follow since $P/L$ is free abelian of rank $b_1(P)$.
For $R_0=\D_4$, $H_1(P;\Q)$ identifies with $V_K$ by $b_Y$, since
all characters of $N$ kill $\D_4'$. This identifies $L$ with the
stated kernel. For any finite-index $M\le E_0$, its characters vanish
on $M\cap L$ by property \textup{(T)}. They thus come from $ML/L$.
Restricting to its finite-index intersection with $P/L$ and using
transfer gives $H^1(M;\C)\cong (V^*\oplus\Vbar^*)^M$, as claimed.
\end{proof}

\begin{remark}
The last assertion concerns subgroups of the quotient. A character of
a subgroup of $G$ containing $\D_4'$ need not a priori vanish on
$\D_4'$. The assertion cannot simply be applied to that subgroup
before passing to the quotient.
\end{remark}

\section{Homology classes with only pseudo-Anosov representatives}
\label{dynamics}
Here we return to arbitrary genus. Let $\Gamma\lhd G_g$ have finite
index and let $W\ne0$ be a rational $G_g$-equivariant quotient of
$H_1(\Gamma;\Q)$. Write $p:\Gamma\to W$ for the period homomorphism,
$\Lambda=p(\Gamma)$ for its image lattice and $\rho$ for the action
of $G_g$ on $W$. This action factors through $G_g/\Gamma$. For an
essential simple closed curve $c$ put
$$
 W_c=\Span_\Q p(\Gamma\cap\Stab(c)).
$$

\begin{theorem}\label{dynamicthm}
For $g\ge3$ the Zariski closure of the periods of reducible elements
is exactly the finite union $\bigcup_c W_c$. Each $W_c$ is proper.
Every representative of a lattice point outside this union is
pseudo-Anosov. Such points have density one in expanding lattice boxes.
\end{theorem}
\begin{proof}
First $W^{G_g}=0$ by transfer, semisimplicity and perfectness of
$G_g$. If $c$ is nonseparating, $W_c\subseteq\ker(I-\rho(T_c))$ by
equivariance. This kernel is proper since the conjugates of $T_c$
generate $G_g$.

Let $c$ separate the surface and let $A,B$ be the images in $G_g$ of
the two mapping class groups with boundary fixed. They commute. Every
element of $\Gamma\cap\Stab(c)$ has a positive power which is a product
of elements of $\Gamma\cap A$ and $\Gamma\cap B$. Indeed first preserve
the sides, split along $c$, then raise the two commuting factors to
a common power killing their finite images. Thus
$$
                           W_c\subseteq W^A+W^B .
$$
If the sum were all of $W$, then for nonseparating curves $a,b$ in
opposite sides we would have
$$
                 (I-\rho(T_a))(I-\rho(T_b))=0.
$$
By conjugation this holds for every disjoint nonseparating pair with
connected complement, in either order.

Embed a four-holed sphere with connected complement of genus $g-3$.
Fix one boundary $a$. Each of the other six lantern curves $b$ forms
such a pair with $a$. For an interior curve, each side in the
four-holed sphere still meets the complement along at least one
uncut boundary. Consequently all six other twists fix
$\operatorname{im}(I-\rho(T_a))$ pointwise. The lantern relation
forces $T_a$ to fix it as well. Since $\rho(T_a)$ has finite order,
this image is zero, contradicting normal generation.

There are finitely many $\Gamma$-orbits of curves, and $W_c$ is constant
on each orbit. A reducible element has a power fixing a curve, and a
periodic element has zero period. Conversely the stabilizer periods
contain a full lattice in each $W_c$, Zariski dense there. Apply the
Nielsen--Thurston classification \cite{FarbMargalit}. The density statement
follows by counting lattice points in proper rational subspaces.
\end{proof}

\begin{corollary}\label{deep}
For every sufficiently large prime $l$, there are classes in
$\Lambda/l\Lambda$ all of whose representatives in $\Gamma$ are
pseudo-Anosov. Each such class has representatives arbitrarily deep
in the lower central series of $\K_g$.
\end{corollary}
\begin{proof}
Reduce the saturated sublattices $W_c\cap\Lambda$. Each misses at least
a factor $l$ in cardinality, so their union cannot exhaust the quotient
for large $l$. For the second assertion let $F=\rho(\K_g)$. We have
$W^F=0$ by transfer from $\Gamma$ to $\Gamma\K_g$ and
\cite[Corollary~C]{PutmanAb}. Define $\Gamma_0=\Gamma$ and
$\Gamma_{j+1}=[\K_g,\Gamma_j]$. Equivariance gives
$$
 |F|p(\Gamma_j)=\Big(\sum_{f\in F}(I-f)\Big)p(\Gamma_j)
                     \ \subseteq\ p(\Gamma_{j+1}),
$$
where the inclusion follows by multiplying commutators with lifts
of the $f$. Thus all residue classes are attained on every $\Gamma_j$
if $l\nmid |F|$. For $j\ge1$ these subgroups lie in
$\Gamma\cap\gamma_j(\K_g)$, with $\gamma_1(\K_g)=\K_g$.
\end{proof}

\section{An explicit test in genus four}\label{explicit}
Return to $N$ and use $p=b_Y|_N$. By Theorem~\ref{intro:exact}
and irreducibility, this realizes $H_1(N;\Q)$ as $V_K$. Indeed the
periods contain $-3w_*$ and all its $H$-translates, and scalar
multiplication by $\zeta$ preserves the image. Put $\OO=\Z[\zeta]$.
The displayed matrices and cocycle give
$\Lambda=p(N)\subseteq\OO[1/3]^{81}$. Write $V_{3,K}=(K^3)^{\otimes3}$.

\begin{proposition}\label{stabs}
For cuts in the standard marking the stabilizer spans are
$$
\begin{array}{c|c|r}
 \text{curve}&W_c&\dim_\Q W_c\\\hline
 12\mid34&0&0\\
 123\mid4&V_{3,K}\otimes Ku&54\\
 \text{curve of }d_4&V_{3,K}\otimes(Ke_0+Ke_1)&108 .
\end{array}
$$
All other cases are their $Q$-translates. The same table holds for
the images of stabilizer periods modulo two, replacing $K$ by
$\F_4=\OO/(2)$ and $\Q$ by $\F_2$.
\end{proposition}
\begin{proof}
For the first cut, a translation commuting with a scalar homothety
of ratio $\lambda\ne1$ must be zero. For the second, the two side
groups are generated by their Lickorish twists. On the fourth handle
the cocycle vanishes, since $d_4,q_4$ centralize $J$. On the first
three handles its values belong to $V_{3,K}\otimes Ku$, as follows
on the generators and by invariance. There is no side interchange.
For the nonseparating curve the upper bound follows by taking
$\ker(I-D_4)$.

For both lower bounds the element $[m,J]$ is supported on the first
three handles. Its period is $-3w_*$. The linear images of the
three-handle group contain all clocks and shifts on these handles.
Indeed $J$ and $P$ supply the scalars and $C_2$, and conjugating by
$q_2$ supplies $A_2$ up to clocks and scalars. Conjugating $A_2$ by
$M_1$ and $M_2$ separately supplies $C_1,C_3$ up to powers, known
clocks and scalars, by taking first differences of $f$. Conjugate
again by $q_1,q_3$ to obtain $A_1,A_3$. Hence the orbit of the
period spans $V_{3,K}\otimes Ku$. The span is closed under $\zeta$
by conjugation by $J$.

The joining twist $m_3$ centralizes $d_4$. At $x_3=1$ the phases
of $M_3$ on $e_0,e_1$ in the last factor are $\zeta^2,1$,
respectively. Thus the two last-factor directions separate. Shifts
on the first three handles give the entire indicated space.

For reduction, the image of $\Lambda$ in $\F_4^{81}$ is all of that
space by the same clock and shift argument applied on four handles
to $-3w_*$. This identifies $\Lambda/2\Lambda$ with $\F_4^{81}$
by dimension over $\F_2$. For the upper bounds the displayed spaces
are given by zero coordinates or the relation $v_1=-\zeta v_0$ on
the last factor, valid integrally away from three. The lower bounds
work unchanged, as the clock eigenvalues are still distinct and
$-3$ is a unit modulo two.
\end{proof}

\begin{theorem}\label{modtwo}
The maximal subspaces of Theorem~\ref{dynamicthm} for $N$ number
$9\,840$. Modulo two the residues with a representative preserving
a multicurve are exactly the union of $9\,840$ subspaces of dimension
$54$ over $\F_4$. Their proportion is at most
$$
                \frac{9\,840}{4^{27}}<5.47\cdot10^{-13}.
$$
Every other residue consists entirely of pseudo-Anosov elements
and meets $N\cap\gamma_j(\K_4)$ for every $j\ge1$.
\end{theorem}
\begin{proof}
The smaller stabilizer spans in Proposition~\ref{stabs} lie in
nonseparating ones. For each line in $E=H/Z$ choose a lift $h$
of one generator. The corresponding three subspaces are sums of two
of the three eigenspaces of $h$. This follows for $C_4$ from $D_4$.
The symplectic group is transitive on lines and conjugation by $H$
cycles the omitted eigenvalue. These arguments hold over both fields.

For distinctness, each subspace is the kernel of the projector
$$
              (I+\alpha^{-1}h+\alpha^{-2}h^2)/3
$$
for the omitted eigenvalue $\alpha$. The annihilator of this kernel
in the dual space is the corresponding left eigenspace. If another
lift $h'$ gives the same kernel then $h'$ acts by a scalar on this
left eigenspace. It commutes with $h$ since their commutator is scalar
and fixes a nonzero covector. If their classes are independent, the
nondegenerate pairing gives $k\in H$ commuting with $h$ but conjugating
$h'$ to $\zeta h'$. This contradicts scalar action on a space
preserved by $k$. Hence the line is recovered, and for fixed $h$ the
three kernels are distinct. The count is $3(3^8-1)/2$.

If a power of an element fixes a curve, first divide by the exponent
over $\Q$ and then reduce the resulting subspace equations modulo two.
This order avoids any problem with even powers. The converse follows
from the actual stabilizer images in Proposition~\ref{stabs}. Counting
the union gives the bound. Finally $F=R(\K_4)$ has order three, so the
last part follows from the proof of Corollary~\ref{deep}.
\end{proof}

\begin{corollary}
If $f\in N$ passes the test of Theorem~\ref{modtwo}, then $c$ and
$f(c)$ fill $\Sigma_4$ for \emph{every} cut $c$ of type $2+2$.
\end{corollary}
\begin{proof}
By \eqref{displacement} the commutator $[f,T_c]$ has period
$(1-\lambda)p(f)$. Modulo two this is multiplication by a nonzero
scalar, preserving the complement of the exceptional union. Thus
$T_{f(c)}T_c^{-1}$ is pseudo-Anosov. Any essential curve disjoint
from both would be fixed by this product.
\end{proof}

\begin{remark}
The proportion is a count of residue classes in the free part of
homology. It makes no assumption about two-torsion in $H_1(N;\Z)$
and uses no random walk.
\end{remark}

\section{What survives when a point is forgotten}\label{marked}

We next compare the periods of a cover of pointed moduli with those of its image after forgetting the marks. In genus four the latter already determine all the periods of the cover. Cutting a
closed surface along a nonseparating curve reduces its genus by one.
This is why a descent result starting at four gives a vanishing result
starting at five.

Write $G_{r,n}=\operatorname{PMod}(\Sigma_{r,n})$ for the mapping class
group of a closed orientable surface of genus $r$ with $n$ ordered marked
points, and $G_r=G_{r,0}$. A point-forgetting map
$F_i:G_{r,n}\to G_{r,n-1}$ has kernel $K_i$. From now on $V$ denotes
an arbitrary coefficient space unless specified otherwise.

\begin{theorem}\label{main}
Let $V$ be a finite-dimensional unitary representation of the group in question.
\begin{enumerate}
\item For $r\ge4$ and $n\ge1$, inflation is an isomorphism
$$
 H^1(G_{r,n-1};V^{K_i})\ \xrightarrow{\sim}\ H^1(G_{r,n};V).
$$
\item For $g\ge5$ and $n\ge0$, one has $H^1(G_{g,n};V)=0$.
\end{enumerate}
\end{theorem}
\begin{corollary}\label{finite}
Every finite-index subgroup of $\Mod(\Sigma_{g,n})$ has $b_1=0$ for $g\ge5$. For $r\ge4$, $n\ge1$ and $\Gamma\le G_{r,n}$ of finite index, pullback gives an isomorphism
$$
 H^1(F_i(\Gamma);\Q)\ \xrightarrow{\sim}\ H^1(\Gamma;\Q).
$$
\end{corollary}
\begin{proof}
Apply Shapiro's lemma to $V=\C[G_{r,n}/\Gamma]$. Its $K_i$-fixed part is the permutation module on $G_{r,n-1}/F_i(\Gamma)$, by identifying functions constant on $K_i$-orbits. Under Shapiro, inflation becomes pullback by $F_i|_\Gamma$, as is seen by evaluation at the identity coset. Pass to rational coefficients by scalar extension. To allow permutations of marks, intersect with the pure group and use transfer.
\end{proof}

\begin{corollary}\label{markedcor}
Write $F:G_{4,n}\to G_4$ for forgetting all marks. For any finite-index
$\Gamma\le G_{4,n}$ with $N\le F(\Gamma)$ one has
$$
 b_1(\Gamma)=2\dim_\C V_4^{F(\Gamma)/N},
 \qquad V_4=(\C^3)^{\otimes4}
$$
with the genus-four action of Section~\ref{g4}. In particular,
$b_1(F^{-1}N)=162$, even after passing to a finite-index subgroup of
$F^{-1}N$ whose image is still $N$.
\end{corollary}
\begin{proof}
Iterate Corollary~\ref{finite} and apply Corollary~\ref{inter}.
\end{proof}
The same argument using Theorem~\ref{centralcovers} gives $b_1(\Gamma)=2\dim_{\C}V_4^{F(\Gamma)}$ whenever $[G,\K_4]\subseteq F(\Gamma)$. Independently, the set of first Betti numbers attained by finite-index
subgroups of the pure group in fixed genus $r\ge4$ is independent of the
number of marks. For one inclusion take images under the forgetful map,
and for the other take full preimages.

Yang proves virtual vanishing independently of property (T) in \cite[Theorem~4.1]{Yang}. Andersen \cite[Theorem~3.4]{Andersen} proves vanishing with finite-image coefficients for $g\ge5$. Fu's vertical vanishing result \cite[Theorem~1.3(1)]{Fu} has the genus-four threshold for finite covers. His comments on that preprint also mention a unitary version.

\begin{corollary}\label{verticalunitary}
Let $f\colon Y\to B$ be the universal curve over a connected finite \'etale level of the moduli space of closed curves of genus four. For every finite-rank unitary local system $\mathcal U$ on $Y$ one has
$$
                     H^0(B,R^1 f_*\mathcal U)=0 .
$$
\end{corollary}
\begin{proof}
After passage to a further finite cover we may assume that the level is fine. Let $\Gamma=\pi_1(B)\le G_4$, let $\Delta=F_1^{-1}(\Gamma)\le G_{4,1}$ and write $\pi=\ker F_1$ for the fundamental group of a fibre. If $U$ is the $\Delta$-module of $\mathcal U$, the space in question is $H^1(\pi;U)^\Gamma$. Unitarity gives a $\Delta$-invariant splitting $U=U^\pi\oplus U_0$.

For $U_0$, induce to $G_{4,1}$. The induced module is finite-dimensional and unitary. Its restriction to $\pi$ is a direct sum of conjugates of $U_0|_\pi$, so it has no $\pi$-invariants. Theorem~\ref{main}(1) and Shapiro's lemma give $H^1(\Delta;U_0)=0$. Since $U_0^\pi=0$, inflation--restriction identifies this group with $H^1(\pi;U_0)^\Gamma$.

The other summand is $\Hom_\Gamma(H_1(\pi;\C),U^\pi)$. For each curve $a$ in a standard symplectic basis, some positive power of $T_a$ belongs to $\Gamma$. It acts unipotently on the source and unitarily on the target, hence trivially on the image of any such homomorphism. The image of $T_a^m-I$ on the source is the line spanned by $[a]$ for $m>0$. Thus the homomorphism kills every basis vector.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{intro:pw}]
Let $q\colon\widetilde\Sigma\to\Sigma_4$ be the cover. Choose $x\in\Sigma_4$ and $\tilde x\in q^{-1}(x)$. Identify $\pi=\pi_1(\Sigma_4,x)$ with the point-pushing subgroup of $G_{4,1}$ so that conjugation on $\pi$ is the usual action of pointed mapping classes. Put $H=q_*\pi_1(\widetilde\Sigma,\tilde x)\le\pi$. The stabilizer of $H$ in $G_{4,1}$ has finite index, since the finitely generated group $\pi$ has only finitely many subgroups of index $[\pi:H]$. Each pointed homeomorphism representing an element of this stabilizer has a unique lift fixing $\tilde x$. Pointed isotopies lift to pointed isotopies, and uniqueness makes the resulting action on $\widetilde\Sigma$ well defined up to isotopy.

A finite orbit under a finite-index subgroup gives a finite orbit under the full group of lifts, by taking finitely many coset representatives. Poincar\'e duality intertwines the action of a lift $\tilde h$ on homology with $(\tilde h^{-1})^*$ on cohomology. Thus a nonzero class with finite orbit would give a nonzero $v\in H^1(H;\C)$ fixed by a finite-index subgroup $\Lambda\le G_{4,1}$ stabilizing $H$. Explicitly, $(\lambda v)(a)=v(\lambda^{-1}a\lambda)$ for $\lambda\in\Lambda$ and $a\in H$.

We first arrange that $\pi\cap\Lambda$ lies in $H$. Let $P$ be the intersection of all subgroups of $\pi$ of index $[\pi:H]$. It is characteristic and of finite index. The deck group $D=\pi/P$ of the corresponding regular cover acts by conjugation on the homology of $P$. Its action is faithful on $H_1(P;\F_\ell)$ for any prime $\ell>6|D|$. Indeed a nonidentity deck transformation has no fixed points, hence has trace $2$ on integral first homology by the Lefschetz formula. The identity has trace $2+6|D|$ by multiplicativity of Euler characteristic, and the traces remain distinct modulo $\ell$. Put $P_\ell=[P,P]P^\ell$, again characteristic and of finite index in $\pi$. Replace $\Lambda$ by its intersection with the kernel of the action on $\pi/P_\ell$ and with the preimage under $F_1$ of symplectic level three. For $a\in\pi\cap\Lambda$, conjugation by $a$ acts trivially on $P/P_\ell=H_1(P;\F_\ell)$. Faithfulness gives
$$
 \pi^\prime:=\pi\cap\Lambda\ \le P\le H .
$$
In particular $v|_{\pi^\prime}\ne0$ by transfer.

Put $\Gamma=F_1(\Lambda)$ and $\Delta=F_1^{-1}(\Gamma)$. The level $B$ corresponding to $\Gamma$ is a finite \'etale cover of the fine level-three moduli space, and its universal curve $f\colon Y\to B$ has fundamental group $\Delta$. By the Riemann existence theorem the finite-index subgroup $\Lambda\le\Delta$ gives a finite \'etale cover $r\colon X\to Y$. As $\Delta=\pi\Lambda$, the action of $\pi$ on the sheets $\Delta/\Lambda$ is transitive with stabilizer $\pi^\prime$ at the identity coset. Thus each fibre of $f\circ r$ is connected. The finite direct image $\mathcal U=r_*\C$ is unitary since its monodromy permutes the sheets, and its restriction to a fibre of $f$ corresponds to $\C[\pi/\pi^\prime]$. Shapiro's lemma gives
$$
 H^0(B,R^1f_*\mathcal U)
   = H^1(\pi;\C[\Delta/\Lambda])^\Gamma
   \cong H^1(\pi^\prime;\C)^{\Lambda/\pi^\prime}.
$$
Indeed the Shapiro map restricts a cocycle to $\pi^\prime$ and evaluates at the identity coset. This coset is fixed by $\Lambda$, so the map intertwines its action with inverse pullback by conjugation on $\pi^\prime$. The latter action factors through $\Lambda/\pi^\prime\cong\Gamma$ since inner automorphisms act trivially on cohomology. The right side contains $v|_{\pi^\prime}$, whereas the left side vanishes by Corollary~\ref{verticalunitary}.
\end{proof}

To prove Theorem~\ref{main} we use the local geometry of \cite[Sections~3--4]{Yang} and the stabilizer comparison of \cite[Section~3.2]{PW} on spaces of cocycle values. Section~\ref{hilbert} discusses the precise extra hypothesis used for Hilbert coefficients.

\section{Twist powers and a compact orbifold}\label{roots}
Fix $r\ge4$. For a twist $T$, one component of the cut surface has genus at least two. The mapping class group of this component, with boundary fixed, maps to a group $A$ containing $T$ centrally. Its abelianization is finite \cite[Theorem 5.1]{Korkmaz}. This includes the $2+2$ cut in genus four. Each eigenspace of $T$ is $A$-invariant, so the determinant on it shows that each eigenvalue is a root of unity. As there are finitely many twist types, take a common multiple $M$ of their orders.

If $b$ is a cocycle and $T^M$ acts trivially, commutation gives $b(T^M)\in V^A$. Projection of $b|_A$ to $V^A$ gives a homomorphism, hence zero. Thus $b(T^M)=0$. The representation and every cocycle therefore factor through
$$
 G_{r,n}(M)=G_{r,n}/\langle\!\langle T_c^M:\ c\text{ essential}\rangle\!\rangle .
$$
By Eyssidieux--Funar \cite[Theorem 2.6]{EF}, this is the fundamental group of the compact K\"ahler orbifold $X_{r,n}(M)$ obtained by taking order-$M$ roots branchwise along the boundary of $\Mb_{r,n}$. We also abbreviate $G_{r,0}(M)$ to $G_r(M)$. In a chart with smoothing parameters $t_j$ for the nodes, write $t_j=z_j^M$. The coarse space is unchanged. Real cohomology is canonically identified with that of $\Mb_{r,n}$, since all isotropy groups are finite.

Degree-one group cohomology equals degree-one cohomology of the orbifold with its flat bundle $\V$. By unitary K\"ahler Hodge theory, it suffices to consider closed holomorphic $\V$-valued one-forms $\alpha$, using the conjugate bundle for the other type. Define
$$
 D_\alpha=[\,\mathrm i\langle\alpha\wedge\overline\alpha\rangle\,]
       \in H^2(\Mb_{r,n};\mathbb R).
$$
Its representative is semipositive. Its class is nonzero for $\alpha\ne0$, by integration against a K\"ahler class to the complementary power.

We recall how to evaluate this class on a family, including one lying entirely in the boundary. Locally choose roots of the nonzero smoothing parameters, ramifying the base at isolated zeros as needed. Set the roots of the persistent nodes equal to zero. Choices differ by finite isotropy and unitary changes of frame, so the pulled-back scalar form is well defined in the orbifold charts. Equivalently, take the root orbifold on the base at isolated zeros and retain the gerbes of roots of the normal lines at persistent nodes. A gerbe here just records a choice of a root line with its finite group of scalar automorphisms. These operations induce isomorphisms on real cohomology. Integrating on an ordinary curve amounts locally to dividing the integral on a ramified chart by its covering degree, with the generic stabilizer normalized out. Thus $D_\alpha$ has nonnegative degree on each test curve, with equality precisely when the tangential restriction is zero. This also follows by pulling the class back to the normalization of each curve in a family.

\section{Vanishing on a rational component with three attachments}
\begin{lemma}\label{four}
Suppose $n\ge1$. Let a four-pointed rational component vary over $B=\Mb_{0,4}\cong\PP^1$. It carries the mark $i$ and is attached at its remaining three points to a fixed connected pointed curve $Y$ of genus $h=r-2$ carrying all other marks. Then $D_\alpha\cdot B=0$.
\end{lemma}
\begin{proof}
We give the local argument, adapting the configuration and diagonal obstruction of Yang \cite[Section~3]{Yang}. At any cusp, the moving component breaks into two three-pointed rational components $P=(p,i,d)$ and $Q=(q,a,b)$, with $p\sim q$ the new node. Here $d,a,b$ are attached to $Y$. Normalize just the new node and order its branches. Its conormal line is $L=L_p\otimes L_q$, the product of cotangent lines at the two branches.

\smallskip\noindent
\textit{Normal coefficients.}
In a flat frame and with $t=z^M$ smoothing this node, write the normal part of $\alpha$ as
$$
 \left(\sum_{k\ge1} v_k z^{k-1}\right)dz.
$$
For $1\le k<M$, the coefficient $v_k$ has normal weight $k/M$. Indeed, changing $t$ to $t'=At$ gives $z'=A^{1/M}z$, and all other chart coordinates, including the other roots after matching branches, change from their restrictions at $z=0$ by $O(z^M)$. Their differentials contribute only $O(z^{M-1})dz$. Thus, apart from flat frame changes, $v_k=A(0)^{k/M}v'_k$. In particular
$$
 s_k=v_k^{\otimes M}\otimes (dt)^{\otimes k}
$$
defines a holomorphic section of $\V^{\otimes M}\otimes L^k$ on the normalization of the rooted boundary with the branches ordered and the inertia retained. The tensor power removes the ambiguity in the choice of $A^{1/M}$, since $d(t')=A(0)\,dt$ in the conormal line. The notation $dt$ denotes a frame of the ordinary conormal line. On the cusp locus with $P,Q$ rigid and the exterior varying, $L$ has a fixed trivialization. The squared norm of $s_k$ there is plurisubharmonic in flat charts. The locus is parametrized by the compact connected stack $\Mb_{h,n+2}$ with the corresponding roots and gerbes. Hence this norm is constant by the maximum principle, and $s_k$ is parallel there. The latter assertion follows locally by differentiating the squared norm.

\smallskip\noindent
\textit{The diagonal test.}
Suppose $s_k$ is nonzero at the cusp. Choose a smooth curve $C$ of genus $h\ge2$ with a fixed-point-free automorphism $\tau$. One may take the smooth model of $v^2=u^{2h+2}+1$ with $\tau(u,v)=(\epsilon u,-v)$ for $\epsilon$ of order $h+1$. The two points at infinity are interchanged. Over a neighborhood of the diagonal $\Delta\subset C\times C$, place $p=x$, $i=y$ on $C$. At $\tau(x)$ attach a fixed rational tail bearing the other marks and the two attachment points for $a,b$ of the fixed component $Q$. Keep $p,q$ unglued in the normalized family. The double attachment of $Q$ raises the genus to $h+1=r-1$. At $x=y$ bubble off $p,i$ together, obtaining precisely a member of the cusp locus above. Since $L_q$ is constant, the pullback of $L$ is
$$
 E=\operatorname{pr}_1^*K_C(\Delta).
$$
Indeed, the blowup separating the sections $p,i$ adds the exceptional divisor to the relative canonical class, and its intersection with $p$ is $\Delta$.

The parallel dual of $s_k|_\Delta$, using $E|_\Delta\cong\mathcal O$, extends locally by flat transport in the coefficient bundle. The extensions agree near $\Delta$ by uniqueness. More explicitly, in small flat charts extend the constant dual vector on the diagonal as the same vector on the chart. The overlap matrices are constant, and the diagonal stabilizers, including the root inertia in the transverse direction, fix the vector. Shrinking to a tubular neighborhood therefore gives a parallel dual. Pairing with $s_k$ gives a scalar holomorphic section of $E^k$ nonzero along $\Delta$. It descends through root charts because invariant functions in a root variable are functions of its $M$th power.

This contradicts Keel's first-order obstruction \cite{Keel,Yang}. In a coordinate $z$ on $C$ a frame for $E$ is $dz_x/(z_y-z_x)$. Under $w=F(z)$, the frame ratio modulo $(z_y-z_x)^2$ is
$$
 1-\tfrac12(F''/F')(z_x)(z_y-z_x).
$$
Via the identification $\mathcal I_\Delta/\mathcal I_\Delta^2\cong K_C$ taking $z_y-z_x$ to $dz_x$, the transition functions of $E^k$ on the doubled diagonal therefore define the class $-\frac{k}{2}\operatorname{at}(K_C)$ in $H^1(C,K_C)$, where $\operatorname{at}(K_C)$ is represented by $d\log F'$. This class is nonzero since $\deg K_C=2h-2$. A section nonzero along $\Delta$ would trivialize it there to first order. This proves $v_k=0$ at every cusp for $1\le k<M$.

\smallskip\noindent
\textit{Back on the rational curve.}
The smoothing parameter is a local coordinate on $B$ at the cusp. On restriction, varying tangential coordinates contribute $O(z^{M-1})dz$ as above. Hence the form has bounded coefficient in the ordinary cusp coordinate $t$. On $B\setminus\{0,1,\infty\}$ write it in flat charts as $f(w)\,dw$. The single-valued subharmonic function $\|f(w)\|^2$ extends across $0,1$ and is $O(|w|^{-4})$ at infinity. The maximum principle gives $f=0$. The degree is zero for every exterior $Y$, including nodal ones, by constancy in the connected family of exteriors.
\end{proof}

\section{A prism and the forgetful map}
\begin{proof}[Proof of Theorem~\ref{main}(1)]
We first treat the second kind of rational component needed below. Suppose it carries marks $i,j$ and two attachments to a connected exterior of genus $r-1$. Glue the labels $a,b,c$ of $\Mb_{0,\{i,j,a,b,c\}}$ to a connected exterior of genus $r-2$, carrying all remaining marks. Denote by $\Delta_{uv}$ the boundary with $u,v$ on a rigid tail. Forgetting $c$ and comparing two fibres over $\Mb_{0,4}$ gives the relation
$$
 \Delta_{ij}+\Delta_{ab}\ \equiv\ \Delta_{ia}+\Delta_{jb}.
$$
On $\Delta_{ia}$ the moving component carries $j$ and has three attachments to a connected exterior, including the rigid tail bearing $i$. On $\Delta_{jb}$ interchange the roles. Lemma~\ref{four} makes the right side have degree zero against the pulled-back $D_\alpha$. Both terms on the left are nonnegative. In particular the degree on $\Delta_{ab}$ vanishes. Here the rigid tail attaches twice to the original exterior, increasing its genus by one. All connected exteriors of genus $r-1$ with the prescribed marks and two attachment points lie in a connected moduli stack. The degree is constant in this family, giving the required vanishing for every such exterior.

Consider the universal stable curve $\Mb_{r,n}\to\Mb_{r,n-1}$ forgetting $i$. Its fibres have the same degree against $D_\alpha$ by proper flatness, equivalently by specialization of the fundamental cycle. This can be checked after base change to a one-parameter smoothing of a labelled stable curve, so no automorphism multiplicities are needed. Take the following trivalent curve in the base.
\begin{enumerate}
\item Take two cycles of length $r-1$ joined by a matching of corresponding vertices. This prism graph has $2r-2$ vertices, $3r-3$ edges and first Betti number $r$.
\item Subdivide an edge $n-1$ times and put one of the remaining labels at each new vertex. Replace vertices by rational curves, gluing at the edges. Every component has exactly three special points.
\end{enumerate}
\begin{center}
\setlength{\unitlength}{1pt}
\resizebox{.98\linewidth}{!}{\begin{picture}(396,87)
\small
\linethickness{.65pt}
\put(12,14){\line(1,0){96}}
\put(12,14){\line(3,4){48}}
\put(108,14){\line(-3,4){48}}
\put(42,30){\line(1,0){36}}
\put(42,30){\line(3,4){18}}
\put(78,30){\line(-3,4){18}}
\qbezier(12,14)(27,22)(42,30)
\qbezier(108,14)(93,22)(78,30)
\put(60,54){\line(0,1){24}}
\put(60,78){\circle*{4.5}}
\put(42,30){\circle*{4.5}}
\put(60,54){\circle*{4.5}}
\put(78,30){\circle*{4.5}}
\put(108,14){\circle*{4.5}}
\put(12,14){\circle*{7}}
\put(2,18){$u$}
\put(60,14){\circle*{7}}
\put(60,14){\line(0,-1){11}}
\put(65,2){$j$}
\put(52,17){$v$}
\put(178,42){\circle{30}}
\put(178,42){\makebox(0,0){$u$}}
\put(178,57){\line(0,1){16}}
\put(175,76){$i$}
\put(193,42){\line(1,0){45}}
\qbezier(189,52)(214,76)(242,52)
\qbezier(189,32)(214,8)(242,32)
\put(253,42){\circle{30}}
\put(253,42){\makebox(0,0){$Y_2$}}
\put(304,42){\circle{30}}
\put(304,42){\makebox(0,0){$v$}}
\put(304,57){\line(0,1){16}}
\put(301,76){$i$}
\put(304,27){\line(0,-1){13}}
\put(301,4){$j$}
\qbezier(315,52)(340,76)(368,52)
\qbezier(315,32)(340,8)(368,32)
\put(379,42){\circle{30}}
\put(379,42){\makebox(0,0){$Y_3$}}
\end{picture}}
\end{center}
\noindent
For $r=4$ with one old mark $j$, the drawing shows the subdivided prism and the two possible positions of the moving mark $i$. The complements $Y_2,Y_3$ have arithmetic genera two and three, respectively. In the middle picture $j$ lies on $Y_2$.

Deleting any vertex leaves a connected graph. As $i$ moves along an original component we obtain the three-attachment curve of Lemma~\ref{four}. Along a subdivision component we obtain the two-attachment curve just treated. At collisions and nodes the universal curve inserts the usual rational bubble. The fibre cycle is the sum of these components, hence has degree zero.

On a smooth fibre away from the other marks, the holomorphic form thus vanishes in the fibre direction. The same argument applies to the conjugate of the antiholomorphic part. The Birman exact sequence identifies the image of the punctured fibre group with $K_i$. Integration on this fibre gives zero restriction in $H^1(K_i;V)$. Inflation--restriction proves (1).
\end{proof}

\section{Coefficient spaces on a cut surface}\label{supportcut}
In Section~\ref{upper}, a single translation $t\in V_4\otimes U$ selected
the smallest subspace of $U$ containing all its coefficients. Here we
need an intrinsic version for a cohomology class. The relevant subspace
will sit inside the coefficient module itself, and we must remove the
dependence on the origin before comparing different cuts.

Let $H$ be a finitely generated group acting unitarily on a finite-dimensional space $V$. Choose a finite generating set $S$ and, for a class $\beta\in H^1(H;V)$, take the representative $b_0$ minimizing $\sum_{s\in S}\|b_0(s)\|^2$. Set
$$
 W_H(\beta)=\Span\{b_0(x):x\in H\}\subseteq V.
$$
The minimizer is unique by orthogonal projection. The cocycle identity makes $W_H(\beta)$ invariant. It is the smallest invariant subspace supporting the class. Indeed, if a representative takes values in an invariant subspace $L$, the orthogonal projection of the minimizer onto $L$ represents the same class and cannot increase the norm. Thus $W_H(\beta)$ is independent of $S$.

\begin{lemma}\label{propagation}
Suppose $H\to B$ is onto with kernel $K$, and $A\le H$ maps onto $B$. Assume the groups are finitely generated except possibly $K$. If $\beta$ inflates from a class $\gamma\in H^1(B;V^K)$, then
$$
 W_H(\beta)=W_B(\gamma)=W_A(\beta|_A)
$$
as subspaces of $V$.
\end{lemma}
\begin{proof}
Inflating a minimizing cocycle on $B$ gives the inclusions of the two outside spaces into the middle one. Conversely the minimizer on $A$ takes values in $V^K$. Its difference from the given inflation is a coboundary with potential in $V^K$, by projecting any potential onto this subspace. Thus it too descends to a representative on $B$, with the same span by surjectivity. The argument for $H$ is identical.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}(2)]
By (1) it suffices to treat $G_g$. Discard the invariant summand of $V$, since $G_g$ is perfect. Fix a class $\beta$ and a nonseparating curve $c$. Let $C_c$ be its stabilizer preserving its two sides. Cutting and capping gives
$$
 1\longrightarrow\langle T_c\rangle\longrightarrow C_c
   \longrightarrow G_{g-1,2}\longrightarrow1 .
$$
For a cocycle $b$ representing $\beta$, we have $b(T_c^M)=0$. Thus the restriction to $\langle T_c\rangle$ is a coboundary by averaging over a cyclic group. The class on $C_c$ therefore inflates from $G_{g-1,2}$ with coefficients $V^{T_c}$. Apply (1) to forget one of the two marks. We obtain an inflation from $G_{g-1,1}$ with coefficients fixed by the kernel of the composite projection. This is where $g-1\ge4$ enters.

If $i(c,d)=1$, a regular neighborhood of $c\cup d$ is a one-holed torus. Let $A$ be the group supported on its complement with the boundary fixed. For the cut along $c$, the rest of the torus becomes a pair of pants. Capping the cut and retaining one mark turns this pair of pants into a once-marked disc. Thus $A\to G_{g-1,1}$ is onto by the capping sequence. It is onto for the cut along $d$ as well. Lemma~\ref{propagation} gives
$$
 W_{C_c}(\beta|_{C_c})=W_A(\beta|_A)=W_{C_d}(\beta|_{C_d}).
$$
This is the coefficient version of the comparison in \cite[Lemma 3.2, Steps 3--4]{PW}. Along a connected Humphries system, adjacent vertices intersect once. The common space is fixed pointwise by each generator $T_c$ because the corresponding class inflates with coefficients in $V^{T_c}$. It is contained in $V^{G_g}=0$. Thus $\beta|_{C_c}=0$ for a nonseparating $c$, hence for all its conjugates.

\smallskip\noindent
\textit{Detecting the global class.}
Take $\beta$ to be the class of a closed holomorphic form $\alpha$ on $X_{g,0}(M)$, as suffices by Hodge decomposition. Consider the ordered normalization of the nonseparating boundary retaining the roots, including the normal $\mu_M$-gerbe. Its map on fundamental groups has image in the image of $C_c$ in $G_g(M)$. Indeed, over the open stratum each loop lifts to the circle bundle of the smoothing normal line, whose circle maps onto the root inertia. Pushing off along this bundle gives a mapping class preserving the vanishing curve and its two branches. The open stratum surjects on the fundamental group since the omitted strata have real codimension at least two.

The restricted class is therefore zero. Its scalar cup product with its conjugate is zero as well. Under the real cohomology identifications this says
$$
 \xi^*D_\alpha=0,\qquad
 \xi:\Mb_{g-1,2}\longrightarrow\Mb_g,\quad (Y,p,q)\longmapsto Y/(p\sim q).
$$
Arbarello--Cornalba \cite[Theorem 2.10 and Remark 2.11]{AC} give injectivity of $\xi^*$ in degree two. Hence $D_\alpha=0$, forcing $\alpha=0$. This proves the theorem.
\end{proof}

\section{Quotients by powers of all Dehn twists}\label{hilbert}
The result below follows from Yang's property \textup{(T)} theorem \cite[Theorem~A]{Yang} by passage to quotients. We give a direct argument for fixed twist orders, since it isolates the role of reduced cohomology in the comparison with genus four.
\begin{theorem}\label{powers}
For $g\ge5$, $n\ge0$ and every fixed positive integer $M$, the group $G_{g,n}(M)$ has property \textup{(T)}.
\end{theorem}
\begin{proof}
For unitary Hilbert coefficients, write $\rH$ for cocycles modulo the closure of the coboundaries, using convergence on finite sets. We show that $\rH(G_{g,n}(M);V)=0$. By Shalom's criterion \cite{Shalom} this suffices, since $G_{g,n}(M)$ is finitely generated.

\smallskip\noindent
\textit{Harmonic representatives.}
By Lemma~\ref{cub:harmonic}, each reduced class on the compact root orbifold has a smooth harmonic representative with values in the associated flat Hilbert bundle. In parallel frames the K\"ahler identities act coordinatewise. The components of types $(1,0)$ and $(0,1)$ are therefore closed, and the latter can be treated by complex conjugation.

\smallskip\noindent
\textit{Forgetting a mark.}
The norm, tensor-power and subharmonicity arguments of Lemma~\ref{four} apply to Hilbert spaces, with the Hilbert tensor product, since $\|v_k^{\otimes M}\|=\|v_k\|^M$. Applying the prism argument to each closed component gives a representative whose periods vanish on $K_i$ after a choice of origin. It follows that each reduced class comes by inflation from the group with one fewer mark with coefficients fixed by $K_i$. Here and below we can work on the original pure group whenever twists have order dividing $M$ on the coefficients. The projection to $V^A$ in Section~\ref{roots} shows that all cocycles factor through the power quotient, and the topology on cocycles is unchanged under this identification. Every twist downstairs lifts to a twist upstairs. These observations also apply to the two marked points created by cutting, since essential twists on the capped cut surface lift to twists disjoint from the cut.

\smallskip\noindent
\textit{Supports and restriction.}
Use closed spans and take the orthogonal representative modulo the closure of coboundaries in $\bigoplus_{s\in S}V$ via evaluation on $S$. The minimality argument is unchanged. In Lemma~\ref{propagation} the projected coboundaries on $A$ are now a sequence. Each factors through $B$ with potential in $V^K$. Their limit factors through $B$ and is in the closure of its coboundaries by lifting a finite generating set of $B$. Thus the support equality holds for reduced classes. The cyclic averaging step is exact, and the marked step gives the required inflation in reduced cohomology. It follows that the restriction to $C_c$ of each of the two closed components is zero in reduced cohomology.

Finally, if a cocycle is a pointwise limit of coboundaries on a subgroup, its contracted scalar cup product with its conjugate is zero in ordinary cohomology there. Indeed, its pairing with every finite bar $2$-cycle is the limit of zero pairings. Over $\C$ this detects the cohomology class. The same conclusion holds on the image of that subgroup in the power quotient since the same approximating potentials work on arbitrary lifts of its elements. Naturality of the classifying map therefore gives $\xi^*D_\alpha=0$ just as above, without any closed-range assumption. Apply this to each of the two types of the harmonic representative. Both vanish, proving the assertion.
\end{proof}
The argument uses a common multiple of the twist orders to work on a compact root orbifold. It supplies no uniform Kazhdan constant as $M$ varies. Yang's approach to the full group in \cite[Sections~5--8]{Yang} treats continuous twist spectra directly.

In genus four let $D_3$ be the normal closure in $G$ of the cubes of all Dehn twists. The affine action $(R,b_Y)$ kills $D_3$. Indeed, the three twist types are represented by $d_1$, $(d_1q_1)^6$ and $J$, with zero translations and linear parts of order dividing three. In particular $D_3\le N$, and the period map on $N$ factors through $N/D_3$. By \eqref{surj} and Theorem~\ref{thm}, the quotient map induces an isomorphism
$$
 H_1(N;\Q)\longrightarrow H_1(N/D_3;\Q).
$$
The latter group has dimension $162$. We next study how to detect periods on all finite covers of this cubic quotient.

\section{Detecting periods by two-cycles}\label{cub:periods}

Let $X$ be a compact connected K\"ahler orbifold of positive complex dimension $d$, with K\"ahler form $\omega$. Put $\Gamma=\pi_1^{\mathrm{orb}}(X)$. In homology we use the orbifold classifying space. Write $c_X$ for its map to $B\Gamma$ and put
$$
 \Omega_X=(c_X)_*\operatorname{PD}_X[\omega^{d-1}]
          \in H_2(\Gamma,\mathbb R).
$$
Real cohomology agrees with that of the coarse space, by averaging over finite stabilizers. We take the orbifold fundamental class with the integration normalization. For finite coverings this convention gives the usual transfer.

We will test degree-one classes on homomorphisms $f_i\colon H_i\to\Gamma$, $1\le i\le k$, satisfying
\begin{equation}\label{cub:cycle}
 \Omega_X\in \sum_i(f_i)_*H_2(H_i,\mathbb R).
\end{equation}
Each $H_i$ is assumed finitely generated. A geometric source of such homomorphisms is a collection of maps $X_i\to X$ whose images in homology span $H_2(X,\mathbb R)$. Indeed each composite $X_i\to B\Gamma$ factors up to homotopy through $B\pi_1^{\mathrm{orb}}(X_i)$.

\subsection*{Harmonic representatives and duality}

For a Hilbert space representation, a bar on $H^1$ denotes the quotient by the closure of the coboundaries for convergence on finite sets. Take a unitary representation $U$ of $\Gamma$, a real character $h$ and $t\in\mathbb R$. Denote the system with monodromy $e^{-th}U$ by $E_t$. We may pass to the underlying real Hilbert space. On the bundle of $U$ with metric connection $\nabla$, the flat differential of $E_t$ is
$$
 D_t=\nabla+t\eta\wedge ,
$$
where $\eta$ is the harmonic representative of $h$, with the convention that parallel transport for $d+t\eta$ along a loop $\gamma$ multiplies by $e^{-t h(\gamma)}$. In particular $E_t$ and $E_{-t}$ pair by the real metric.

\begin{lemma}\label{cub:harmonic}
Every reduced degree-one class with coefficients in $E_t$ has a smooth harmonic representative $u$ for $D_t$. If $th\ne0$, reduced and ordinary degree-one cohomology coincide. For $t=0$, the two types of a complex harmonic one-form are separately closed. For real $u$ and arbitrary $t$ the form $Ju=-u\circ J_X$, where $J_X$ is the complex structure, is harmonic for $D_{-t}$. Moreover
\begin{equation}\label{cub:energy}
 \int_X\langle u\wedge Ju\rangle\wedge\omega^{d-1}
    =(d-1)!\,\|u\|_2^2
\end{equation}
with volume form $\omega^d/d!$.
\end{lemma}

\begin{proof}
A cocycle defines a flat affine bundle modelled on $E_t$. A smooth section exists by local averaging over the finite isotropy groups and an affine partition of unity. Its differential in affine flat charts is a smooth closed form representing the cocycle, up to coboundary. Conversely, primitives of a closed form on simply connected charts give its period cocycle by continuation. A principal period cocycle gives a global primitive after changing the starting value. This also describes the usual identification of degree-one cohomology with that of the fundamental group.

In the $L^2$ space of one-forms subtract the orthogonal projection onto the closure of the image of $D_t$ on smooth sections. The remainder $u$ is weakly closed and coclosed. In parallel unitary charts for $U$, the Laplacian acts by the same scalar-coefficient elliptic system on each Hilbert coordinate. Scalar interior estimates of every order, squared and summed over coordinates, give smoothness and
$$
 \|u\|_\infty\le C_{X,t\eta}\|u\|_2
$$
independently of $U$. One may use finite coordinate projections and pass to the limit in the local Sobolev norms. The argument on uniformizing charts is equivariant under the finite local groups.

For clarity, let $D_t a_j$ converge in $L^2$ to a smooth form $w$. On a lifted ball in flat frames, choose a primitive $F$ of $w$. The Poincar\'e inequality gives $a_j-F=v_j+o_{L^2}(1)$ for constant vectors $v_j$. The flat frames and their inverses are bounded on the finitely many relatively compact charts used here. Continue $F$ along overlapping balls around each generator loop, starting on the same ball for every loop. On overlaps of positive volume the constants agree up to $o(1)$ after continuation. This remains true for isotropy transitions by equivariance. Returning to the first ball shows that the periods differ from the coboundary of the initial constant by $o(1)$ on the generators. Hence projection preserved the reduced class. If $th(s)\ne0$ for some $s$, then $I-e^{-th(s)}U(s)$ is invertible by a geometric series, using $s^{-1}$ if necessary. Convergence on $s$ of coboundaries forces their potentials to converge. Thus the space of coboundaries is closed in this case.

On the complexification use the harmonic bundle identities of \cite[Section~2]{Simpson}. We spell out the computation to cover Hilbert coefficients. Set
$$
 D'_t=\partial_U+t\eta^{0,1}\wedge,\qquad
 D''_t=\bar\partial_U+t\eta^{1,0}\wedge .
$$
These operators square to zero and anticommute, since the two types of the scalar harmonic form $\eta$ are separately closed. If $\Lambda_\omega$ is adjoint to wedging by $\omega$, the K\"ahler commutator identities give
$$
 [\Lambda_\omega,D''_t]=-\mathrm i(D'_t)^*,\qquad
 [\Lambda_\omega,D'_t]=\mathrm i(D''_t)^*.
$$
The additional terms follow from the wedge and contraction identities for the conjugate components of a real one-form. All identities hold coordinatewise in the same unitary charts. Expanding the anticommutators gives $\Delta_{D_t}=2\Delta_{D'_t}=2\Delta_{D''_t}$. At $t=0$ this Laplacian preserves type. Multiplication by $\mathrm i^{p-q}$ in bidegree $(p,q)$ is unitary and intertwines $D''_t$ with $-\mathrm iD''_{-t}$. In degree one it acts by $-J$, proving the duality assertion. Evaluating in a real orthonormal frame of pairs $e,J_X e$ gives \eqref{cub:energy}.
\end{proof}

\begin{proposition}[Restriction estimate]\label{cub:unitary}
Assume \eqref{cub:cycle}. For $th\ne0$ the restrictions along the $f_i$ are jointly injective on $H^1(\Gamma,E_t)$. For $t=0$ they are jointly injective on $\overline H^1(\Gamma,U)$. More precisely, for fixed finite generating sets $S$ of $\Gamma$ and $T_i$ of $H_i$, write
$$
 \delta_S(b)=\inf_v\max_{s\in S}
      \|b(s)+(U(s)-I)v\|.
$$
For every unitary $U$ and every cocycle $b$ with coefficients in $U$ one has
$$
 \delta_S(b)\le C\max_i\delta_{T_i}(f_i^*b)
$$
with $C$ independent of $U$ and $b$.
\end{proposition}

\begin{proof}
Use real coefficients and let $u$ represent $b$ as in Lemma~\ref{cub:harmonic}. Write $a$ for the period cocycle of $Ju$. The class of $\langle u\wedge Ju\rangle$ is the pullback of the contracted group cup product of their period classes. This follows from naturality of the cup product with the parallel pairing $E_t\otimes E_{-t}\to\mathbb R$ and the degree-one identification. Equivalently, one can compute it by local primitives in flat charts and their constant differences on overlaps. Replacing the first period cocycle by $b$ does not change the evaluation on any finite bar cycle, since coboundaries contribute zero and evaluation is continuous for pointwise convergence. Consequently the right side of \eqref{cub:energy} equals the evaluation of $b\smile a$ on $\Omega_X$. This proves the first injectivity assertion.

For $t=0$ integration over fixed loops and the uniform supremum bound give
$$
 \max\{\delta_S(b),\max_{s\in S}\|a(s)\|\}\le C_1\|u\|_2 .
$$
Here one uses a zero starting value for the primitives, and the distance to coboundaries is unchanged by taking the closure. Fix finite real bar cycles in the $H_i$ realizing \eqref{cub:cycle}. In each group change $f_i^*b$ independently by a coboundary approaching its displacement infimum. On $[x\mid y]$ the contracted cup product before pullback is $\langle b(x),U(x)a(y)\rangle$. Bounding these two factors by word lengths in $T_i$ and $S$, respectively, gives
$$
 (d-1)!\,\|u\|_2^2\le C_2\|u\|_2\max_i\delta_{T_i}(f_i^*b).
$$
This proves the estimate, including the case $u=0$.
\end{proof}

Condition \eqref{cub:cycle} with $\Omega_X=0$ gives vanishing of all the indicated classes directly from \eqref{cub:energy}. More generally, the restriction estimate also holds if fixed classes $z_i\in H_2(X,\mathbb R)$ with $(c_X)_*z_i\in(f_i)_*H_2(H_i,\mathbb R)$ satisfy
$$
 \int_X D\wedge\omega^{d-1}\le C_0\sum_i|\langle[D],z_i\rangle|
$$
for every closed semipositive $(1,1)$-form $D$. Indeed $\langle u\wedge Ju\rangle$ is such a form, as is seen by evaluating on $(v,J_Xv)$.

\subsection*{Real characters}

Recall that $[h]\in\Sigma^1(\Gamma)$ if the full subgraph at nonnegative $h$-height in a Cayley graph is connected, for a nonzero homomorphism $h\colon\Gamma\to\mathbb R$. We use the exponential twist criterion of \cite[Theorem~D]{PaperI}. In a direction in $\Sigma^1$, all unitary coefficients twisted by $e^{-th}$ have vanishing first cohomology for sufficiently large $t$, with a threshold independent of the coefficients. Outside $\Sigma^1$ a single unitary representation gives nonzero classes for every $t>0$, with restrictions zero on every finitely generated subgroup of $\ker h$.

\begin{theorem}\label{cub:transfer}
Under \eqref{cub:cycle}, if $[h]\notin\Sigma^1(\Gamma)$, some $i$ satisfies
$$
 h\circ f_i\ne0,\qquad [h\circ f_i]\notin\Sigma^1(H_i).
$$
If the derived subgroup of every finite-index subgroup of every $H_i$ is finitely generated, the same holds for $\Gamma$.
\end{theorem}

\begin{proof}
Take the nonzero classes from the criterion. If every nonzero restriction of $h$ were in the corresponding invariant, one sufficiently large $t$ would make the class principal on all those groups. Its restrictions to the other groups are already principal, contradicting Proposition~\ref{cub:unitary}.

For a finite-index subgroup $P$ of $\Gamma$ pull back the K\"ahler metric to the corresponding cover. Its class $\Omega$ is the transfer of $\Omega_X$, by Poincar\'e duality and naturality of transfer. Pulling $BP\to B\Gamma$ back to $BH_i$ gives finitely many classifying spaces of finite-index subgroups of $H_i$. Transfer of the cycles in \eqref{cub:cycle} gives the required expression on the cover. The Bieri--Neumann--Strebel theorem \cite{BNS} says that the entire character sphere is in $\Sigma^1$ precisely when the commutator is finitely generated. Apply the first assertion to this cover.
\end{proof}

\begin{lemma}\label{cub:scale}
For fixed $U$ and $h\ne0$, the nonvanishing of $H^1(\Gamma,E_t)$ is independent of $t>0$.
\end{lemma}
\begin{proof}
Multiplication by $t^p$ in bidegree $(p,q)$ intertwines $D''_1$ and $D''_t$ and is bounded with bounded inverse in each degree. It identifies the reduced cohomologies of the two $L^2$ complexes. In detail, take the weak domains of the differentials. Smooth forms are dense in the graph norms by mollification in local unitary charts, finite averaging and partitions of unity. The closed forms orthogonal to the closure of the exact forms are precisely the weakly harmonic forms and hence are smooth by ellipticity. The Laplacian identities in Lemma~\ref{cub:harmonic} identify these spaces with the harmonic spaces of $D_1$ and $D_t$, respectively. Each nonzero flat harmonic form represents a nonzero ordinary class since a global primitive would contradict orthogonality to exact forms. The converse follows from Lemma~\ref{cub:harmonic} and closedness of the coboundaries.
\end{proof}

\section{The cubic quotient and a single lantern period}\label{cub:quotient}

For the closed surface $\Sigma_g$ of genus $g\ge3$ let
$$
 \Pi_g=G_g/
 \langle\!\langle T_c^3\mid c\text{ an essential simple closed curve}\rangle\!\rangle .
$$
We impose the relations for separating as well as nonseparating twists. By \cite[Theorem~2.6]{EF}, $\Pi_g$ is the orbifold fundamental group of the compact K\"ahler orbifold $X_g$ obtained by taking third roots along the local boundary branches of $\overline{\mathcal M}_g$.

\begin{theorem}\label{cub:fg}
For every finite-index subgroup $P$ of $\Pi_g$ the group $P'=[P,P]$ is finitely generated. Every subgroup between $P'$ and $P$ is finitely generated.
\end{theorem}

\begin{proof}
We exhibit two-cycles spanning $H_2(X_g,\mathbb R)$ with virtually abelian source groups. The computation uses the degree-two description of \cite[Theorem~2.2]{AC} and the test families of \cite[Section~2]{GKM}. The root construction leaves the real cohomology unchanged, by the finite stabilizer argument. We use the classes pulled back from the usual moduli stack. Write an arbitrary degree-two class as
$$
 D=a\lambda_{\mathrm H}-b_0\delta_{\mathrm{irr}}
           -\sum_{i=1}^{\lfloor g/2\rfloor}b_i\delta_i .
$$
Here $\lambda_{\mathrm H}$ is the Hodge class, $\delta_{\mathrm{irr}}$ is the nonseparating boundary class and $\delta_i$ is the separating boundary class of type $i+(g-i)$.

For the rational families the moving component is a four-pointed rational curve parametrized by $\overline{\mathcal M}_{0,4}$. The Hodge class has degree zero since the normalizations of the positive-genus components are constant and the graph contribution to the Hodge bundle is constant. Equivalently, residues on the labelled attaching branches determine the part complementary to holomorphic differentials on the fixed components. Each persistent node contributes $-1$ to the boundary of its type, by the normal line formula and the degree of a cotangent line on $\overline{\mathcal M}_{0,4}$. Each of the three degenerations contributes one new node.

\begin{enumerate}
\item Glue all four branches to a fixed smooth curve of genus $g-3$ at four distinct points. All seven nodes in the computation are nonseparating. The degree of $D$ is $b_0$.
\item For $1\le i\le\lfloor g/2\rfloor$, attach one branch to a fixed curve of genus $i$ and the other three to a single fixed curve of genus $g-2-i$. Even when this last genus is zero, the three marked points give stability. The first node is separating of type $i$ and the remaining three are nonseparating. Each new node is nonseparating, since both components of the split rational curve meet the same fixed three-pointed curve. The degree is $b_i$.
\item Attach a varying elliptic tail to a fixed curve of genus $g-1$. The degree is a positive multiple of $a-12b_0+b_1$, by the identities $\delta_{\mathrm{irr}}=12\lambda_{\mathrm H}$ and $\psi=\lambda_{\mathrm H}$ on $\overline{\mathcal M}_{1,1}$.
\end{enumerate}
The degrees separate all classes. This calculation uses labelled gluing maps, so their possible generic degrees do not change the spanning assertion.

We describe the lifts to $X_g$. Each persistent node has a normal line given by the tensor product of the two tangent lines at the attaching points. Over the gerbe of cube roots of this normal line, the identically zero smoothing section has the zero section as its cube root. At new transverse nodes take third roots of the vanishing parameters on the base. These choices give maps to $X_g$ in the local branch charts, compatible on overlaps since the branches corresponding to the persistent nodes are labelled. The resulting fundamental classes map to nonzero multiples of the classes just computed. The orbifold fundamental group of a root gerbe maps onto that of its base with finite kernel, by the homotopy sequence with fibre $B\mu_3$.

Thus the fundamental group of each rational source surjects with finite kernel onto the Euclidean triangle group $\Delta(3,3,3)$. For the elliptic tail the effective source after removing the generic involution and the persistent inertia is the spherical triangle orbifold of orders $2,3,3$. Indeed the smooth elliptic orbifold after rigidification has orders $2,3$ and one cusp, and the degeneration at the cusp is transverse. The elliptic source group is therefore finite. To see that the rational source groups are virtually abelian, pass to the preimage of the translation subgroup of the triangle group and then to the centralizer of the finite kernel. Both operations have finite index. The commutators are then central of bounded order, so sufficiently high common powers of finitely many generators generate an abelian subgroup of finite index.

We can now apply Theorem~\ref{cub:transfer} since all finite-index subgroups of finitely generated virtually abelian groups have finitely generated commutator. Finally $P/P'$ is finitely generated abelian, and all its subgroups are finitely generated.
\end{proof}

\begin{corollary}\label{cub:abelian}
For $P$ as in Theorem~\ref{cub:fg}, the set
$$
 \mathcal V(P)=\{\chi\in\operatorname{Hom}(P,\mathbb C^\times)
                   \mid H^1(P,\mathbb C_\chi)\ne0\}
$$
is finite and consists of torsion characters. There is a finite abelian quotient $q\colon P\to A$ such that, for every finite-index subgroup $L$ with $P'\le L\le P$, restriction gives an isomorphism
$$
 H^1\big(q^{-1}(q(L)),\mathbb Q\big)\longrightarrow H^1(L,\mathbb Q).
$$
In particular the first Betti numbers of these $L$ are uniformly bounded for fixed $P$.
\end{corollary}

\begin{proof}
Write $B=P/P'$. For $\chi\ne1$, $H^*(B,\mathbb C_\chi)=0$, since a central element acting by a nonidentity scalar must act trivially on cohomology. Inflation and restriction give
$$
 H^1(P,\mathbb C_\chi)
  \cong\operatorname{Hom}_B(H_1(P',\mathbb C),\mathbb C_\chi).
$$
The $B$-module $H_1(P',\mathbb C)$ is finite-dimensional by Theorem~\ref{cub:fg}. Its one-dimensional quotients give only finitely many characters. Each value is an algebraic unit by the action on the integral lattice modulo torsion. All conjugate characters occur since the module is defined over $\mathbb Q$. If $h=-\log|\chi|$ were nonzero, Lemma~\ref{cub:scale} on the cover for $P$ would give infinitely many such characters, by varying $t>0$ with the same unitary part $\chi/|\chi|$. Therefore every conjugate value has absolute value one. Kronecker's theorem gives roots of unity, and $P$ is finitely generated.

Take $q$ to have kernel the intersection of the kernels of these characters. By Shapiro's lemma and the decomposition of the regular representation of $P/L$,
$$
 b_1(L)=\sum_{\substack{\chi\in\mathcal V(P)\\\chi|_L=1}}
                   \dim_{\mathbb C}H^1(P,\mathbb C_\chi).
$$
The same terms occur for $q^{-1}(q(L))$. Restriction is injective by transfer, which proves the assertion.
\end{proof}

For the full inverse image of any finite-index subgroup of $\Pi_g$ in $G_g$, inflation is an isomorphism in rational degree one. Indeed the kernel is generated by twist cubes, and each has zero rational class in the inverse image by \cite[Theorem~A]{PutmanAb}. This transfers the Betti number comparison. Finite generation of the derived subgroup of the inverse image would require a separate argument.

\subsection*{The four elliptic tails}

Return to genus four and put $\Pi=\Pi_4$. In the lantern of Section~\ref{lanterncentres} put
$$
 J_1=J_{12},\qquad J_2=J_{23},\qquad n=J_2J_1^{-1},\qquad
 L_\triangle=\langle J_1,J_2,J_3\rangle\le\Pi_4,
$$
using the same letters for the twists and their images. We first identify the subgroup that carries the periods.

\begin{lemma}\label{cub:triangle}
The subgroup $L_\triangle$ is the Euclidean triangle group $\Delta(3,3,3)$. Its translation lattice $A_\triangle$ has basis $n,J_1nJ_1^{-1}$. The map
$$
 H_2(A_\triangle,\mathbb Q)\longrightarrow H_2(\Pi_4,\mathbb Q)
$$
is surjective.
\end{lemma}

\begin{proof}
A twist about the boundary of a handle is trivial in $\Pi_4$. Indeed the two-chain relation writes its twist as $(ab)^6$ for a braid pair. With $a^3=b^3=1$ put $x=ab^{-1}$, $y=axa^{-1}$ and $z=aya^{-1}$. The braid relation gives $y=zx$ and hence $z=xy$, $x=yz$ by conjugation. Thus $yxy^{-1}=x^{-1}$ and $z^2=(xy)^2=y^2$. By cyclic symmetry $x^2=y^2=z^2$. Conjugating $x^2$ by $y$ gives $x^4=1$. Since $y=(aba)^{-1}$, we have $(ab)^6=(aba)^4=1$.

The lantern relation now gives a surjection from $\Delta(3,3,3)$ onto $L_\triangle$. In the abstract triangle group write $c,d$ for the first two rotations and $t=dc^{-1}$. The kernel of the map taking each positive cusp generator to $1$ modulo three is generated by $t,ctc^{-1},c^2tc^{-2}$. The relations $d^3=(cd)^3=1$ give the product of these three elements equal to one in both cyclic orders. The kernel is consequently abelian and generated by the first two conjugates.

The affine action $(R,b_Y)$ of \cite{YangFour} factors through $\Pi_4$ by the end of Section~\ref{hilbert}. As computed in Section~\ref{lanterncentres}, the images of $t$ and $ctc^{-1}$ are translations by a nonzero vector and its rotation by a primitive cube root of unity. These vectors are real-linearly independent and the image of $c$ retains order three modulo translations. This proves the asserted isomorphism and basis.

Consider the labelled gluing map
$$
 \xi\colon\overline{\mathcal M}_{2,1}\times\overline{\mathcal M}_{2,1}
     \longrightarrow\overline{\mathcal M}_4
$$
and the family $F$ attaching four fixed elliptic tails to the moving four-pointed rational curve. Lift these to the orbifold as in Theorem~\ref{cub:fg}, taking roots on all local branches of new nodes. For $\xi$ the image of the source fundamental group is finite. To see this, work over the open stratum, whose inclusion is surjective on orbifold fundamental groups since loops may be moved off the divisors. Choosing smoothing circle coordinates gives lifts to mapping classes on the two genus-two sides with boundary fixed. Different choices introduce powers of the common boundary twist. These lie in the same product of the commuting images of the two mapping class groups with boundary. Both images are finite by \cite[Theorem~3]{HumCubic}, since all nonseparating twists on either side have cube one. For $F$ the persistent twists vanish by the two-chain argument. The three cusp loops map to the interior twists of the lantern. Thus the image is $L_\triangle$ up to conjugacy.

The images of $H_2$ of these two sources span $H_2(X_4,\mathbb Q)$. Indeed, if a class $D$ in the notation above pulls back to zero by $\xi$, fixing the second factor gives
$$
 a\lambda_{\mathrm H}-b_0\delta_{\mathrm{irr}}-b_1\delta_1+b_2\psi=0
 \quad\text{on }\overline{\mathcal M}_{2,1}.
$$
The last term is from the normal line at the gluing node. The only relation among these classes is $10\lambda_{\mathrm H}=\delta_{\mathrm{irr}}+2\delta_1$ by \cite[Lemma~1.4, Proposition~1.9 and Theorem~2.2]{AC}. Hence $D=b_0(10\lambda_{\mathrm H}-\delta_{\mathrm{irr}}-2\delta_1)$. On $F$ each of the four persistent nodes contributes $-1$ to $\delta_1$ and the three degenerations contribute $1$ each to $\delta_2$. The resulting degree is $4b_1-3b_2=8b_0$ in the labelled normalization. Thus the two pullbacks detect $D$.

The classifying map $X_4\to B\Pi_4$ surjects on second homology by the Hopf exact sequence for the orbifold classifying space. The contribution of $\xi$ is zero over $\mathbb Q$ since it factors through a finite group. That of $F$ factors through $L_\triangle$, and inclusion of the index-three subgroup $A_\triangle$ surjects on rational homology by transfer.
\end{proof}

\subsection*{Stable displacement}

For an affine isometric action $x\mapsto U(g)x+b(g)$ on a Hilbert space, put
$$
 \tau_b(g)=\lim_{j\to\infty}\frac{\|b(g^j)\|}{j}
          =\|\operatorname{proj}_{\ker(I-U(g))} b(g)\|.
$$
The equality follows from the mean ergodic theorem. The limit is independent of the origin and invariant under conjugating $g$.

\begin{theorem}\label{cub:lantern}
For a fixed finite symmetric generating set $S$ of $\Pi_4$, every affine isometric Hilbert action satisfies
$$
   \delta_S(b)\le C_S\tau_b(n),\qquad
   \tau_b(n)\le |n|_S\,\delta_S(b).
$$
Moreover $H_2(\Pi_4,\mathbb Q)\cong\mathbb Q$. For each finite-index subgroup $P\le\Pi_4$ the restrictions to
$$
 P\cap hL_\triangle h^{-1},\qquad h\in P\backslash\Pi_4/L_\triangle ,
$$
are jointly injective on reduced first cohomology with arbitrary unitary coefficients on $P$. The closed lifts of $n$ span $H_1(P,\mathbb Q)$.
\end{theorem}

\begin{proof}
By Lemma~\ref{cub:triangle}, condition \eqref{cub:cycle} holds with the single subgroup $A_\triangle$. To use Proposition~\ref{cub:unitary}, set $x=n$, $y=J_1nJ_1^{-1}$ and restrict to this lattice. Its displacement infimum on the pair $x,y$ is at most $\max(\tau_b(x),\tau_b(y))$. Indeed the cocycle identity gives
$$
  (I-U(y))b(x)=(I-U(x))b(y).
$$
By the joint spectral theorem, on the part where $|1-U(x)|\ge\epsilon$ the two values are a coboundary with potential $(I-U(x))^{-1}b(x)$. Use the other operator on the remaining part where $|1-U(y)|\ge\epsilon$. The projections on the unused part converge strongly to the joint invariant projection as $\epsilon\downarrow0$. Its values on the two vectors have norms bounded by the respective stable displacements. This proves the first inequality by conjugacy. The second follows by spelling $n$ as a word in $S$ and taking the infimum over origins.

The dimension bound for $H_2$ follows from Lemma~\ref{cub:triangle}. If the dimension were zero, \eqref{cub:energy} and the cup product calculation would force every reduced unitary class to vanish. But the linear part $R$ of the affine action above has finite image and hence preserves an inner product. Its cocycle has positive displacement on $n$, proving equality.

Transfer of \eqref{cub:cycle} to the cover for $P$, now using the subgroup $L_\triangle$, gives precisely the indicated intersections by the double coset decomposition. Apply Proposition~\ref{cub:unitary} on that cover.

Finally put $Y=\Pi_4/P$ and choose representatives $t_y$ of its left cosets. For $\varphi\colon P\to\mathbb R$ the Shapiro cocycle with coefficients in $\ell^2(Y)$ is
$$
 b(g)(y)=\varphi(t_y^{-1}gt_{g^{-1}y}).
$$
Projection onto the $n$-invariants averages over the cycles $C$ of $n$ on $Y$. Telescoping around each such cycle yields, for $y_C\in C$,
$$
 \tau_b(n)^2=\sum_C
      \frac{|\varphi(t_{y_C}^{-1}n^{|C|}t_{y_C})|^2}{|C|}.
$$
If $\varphi$ vanishes on all these closed lifts then $\delta_S(b)=0$. The coefficient space is finite-dimensional, so the coboundaries are closed. Shapiro's lemma gives $\varphi=0$. Duality and extension of scalars prove rational spanning.
\end{proof}

\begin{corollary}\label{cub:kill}
The group $\Pi_4$ fails property \textup{(T)}. Every quotient in which the image of $n$ has sublinear word growth has property \textup{(T)}. In particular this holds for
$$
 \Pi_4/\langle\!\langle n^m\rangle\!\rangle\qquad (m\ge1).
$$
\end{corollary}
\begin{proof}
The affine action with a nonzero translation has no fixed point, so the Delorme--Guichardet theorem \cite{BHV} excludes property \textup{(T)}. Conversely if the image $\bar n$ in a quotient satisfies $|\bar n^j|/j\to0$, every affine isometric action of the quotient has $\tau_b(\bar n)=0$ by the word-length bound on displacement. Applying Theorem~\ref{cub:lantern} to the inflated action gives almost fixed points for every such action. Shalom's characterization of property \textup{(T)} by vanishing of reduced first cohomology for finitely generated groups \cite{Shalom} gives the conclusion.
\end{proof}

\begin{corollary}
Every homomorphism from a finite-index subgroup of $\Pi_4$ to a free group has cyclic image.
\end{corollary}
\begin{proof}
By the Nielsen--Schreier theorem a noncyclic image would be free of finite rank $r\ge2$. If $P$ surjected onto $F_r$, then $H_1(P',\mathbb Q)$ would surject onto $H_1(F_r',\mathbb Q)$. The former is finite-dimensional by Theorem~\ref{cub:fg}. The latter is infinite-dimensional, since the universal abelian cover of a bouquet of $r$ circles contains infinitely many edge-disjoint unit squares in two coordinate directions. Their cycles are independent in the homology of this graph.
\end{proof}

\begingroup
\raggedright
\IfFileExists{mcgsiam.bst}{\bibliographystyle{mcgsiam}}{\bibliographystyle{siam}}
\bibliography{biblio}
\endgroup
\end{document}